\documentclass[11pt]{article}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Sharp Boundary Observational Ambiguity in Exact Relativistic Plane Waves:
            Ricci Focusing, Weyl Curvature, and Gravitational Memory},
  pdfauthor={Elias De Jesus},
  pdfsubject={General relativity; plane wave spacetimes; observational ambiguity},
  pdfkeywords={plane waves; pp-waves; Raychaudhuri; optical scalars; gravitational
               memory; Krein string; transfer matrix; rigidity}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{scope}[theorem]{Scope}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\QQ}{\mathbb{Q}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\e}[1]{\times 10^{#1}}

\title{\textbf{Sharp Boundary Observational Ambiguity in Exact Relativistic
Plane Waves: Ricci Focusing, Weyl Curvature, and Gravitational Memory}}
\author{Elias De Jes\'us\\
\small Independent Researcher\\
\small ORCID: \href{https://orcid.org/0009-0007-0190-9143}{0009-0007-0190-9143}\\
\small Original version archived at \href{https://doi.org/10.5281/zenodo.24950033}%
{doi:10.5281/zenodo.24950033}\ \ (concept
\href{https://doi.org/10.5281/zenodo.24950032}{10.5281/zenodo.24950032})}
\date{7 December 2026\quad (revised 2 January 2027)}

\begin{document}
\maketitle

\begin{abstract}
We study what endpoint measurements determine about curvature in exact relativistic
plane waves. Smooth, non-isometric vacuum sandwich waves can have identical endpoint
areas at every amplitude even though the weighted shear and expansion contributions
differ. The differences cancel exactly. For an explicit piecewise-constant pair we find
$S_A-S_B=-(E_A-E_B)=\tfrac{109}{60}\varepsilon^4+O(\varepsilon^6)$, and optical
compensation persists under smoothing.

In the isotropic model we quantify the known extremality of a positive constant
profile $f_0$ among caustic-free profiles with the same scalar transfer matrix at
a fixed amplitude $\varepsilon_0$. An exact deficit identity in
$r=\log(\psi/\psi_0)$ yields
$\int_0^L(f_0-f)\,\dd u\geq [2\pi^2/(\varepsilon_0 L^2)]\int_0^L r^2\,\dd u$.
For suitable smooth nonconstant baselines we construct families of arbitrarily
large finite dimension preserving both the complete scalar transfer matrix of the
isotropic model at that amplitude and the total integrated curvature. The construction
does not establish simultaneous preservation of both transverse transfer matrices
of a vacuum wave.

For bounded measurable nonnegative profiles, the isotropic Ricci and fixed-polarization
vacuum endpoint-area measurements distinguish exactly the same pairs of profiles.
In the fixed-polarization vacuum model, the amplitude-resolved endpoint Jacobi matrix
contains the same information as the endpoint area. The interior area history,
however, determines the nonnegative Weyl profile on a caustic-free interval through
a third-order reconstruction formula.
\end{abstract}

\tableofcontents

\section{Introduction and principal results}

\subsection{The governing question}

A collective geometric response may be exactly predictable while concealing a great deal
about the curvature distribution that produced it. Whether the concealed information is
recoverable depends on the \emph{observation geometry}: on which projection of the
geometry the observer has access to, and on what structural constraints the admissible
physical domain carries.

The antecedent of this paper \cite{DeJesus2026} established that phenomenon for a boundary
value problem,
\begin{equation}\label{eq:shortcut}
  \psi'' = -\frac{\varepsilon}{2} f(u)\,\psi \quad\text{on } [0,L],
  \qquad \psi(L)=1,\quad \psi'(L)=0,
\end{equation}
with endpoint area response $\Delta A_f(\varepsilon) = 1-\psi_f(0;\varepsilon)^2$: two
distinct nonnegative profiles can produce the \emph{same} response at every amplitude
$\varepsilon$, not merely to some perturbative order, and the maximal discrepancy in the
second curvature moment compatible with that coincidence was computed exactly.

That is a statement about an ordinary differential equation. The present paper asks what
it becomes in general relativity, and the answer is more structured than a simple
transfer. Our results fall into three groups: a \emph{negative} group identifying what
boundary data cannot see, a \emph{positive} group identifying what suffices, and a
\emph{rigidity} group identifying when the negative phenomenon cannot occur at all.

\subsection{What is attributed, stated first}

Two prior results bound the originality of this paper and are stated before our own, so
that no reader has to reconstruct the boundary.

First, the residual coordinate freedom of the Brinkmann form---which is what converts a
statement about coordinate profiles into a statement about spacetimes---is classified by
Holland and Sparling \cite[Thm.~7]{HollandSparling2024}: two Brinkmann plane waves are
isometric if and only if their profiles are related by an affine reparametrization of the
null coordinate together with a constant rotation, in the precise form recalled as
Theorem~\ref{thm:HS} below. We re-derive the specialization we need, symbolically and
independently, in \S\ref{sec:noniso}, but we claim no priority for it.

Second, the \emph{same} paper \cite[Thm.~8]{HollandSparling2024} proves that plane-wave
isometry admits \emph{no complete Borel invariant at all}: there is no Borel measurable
map into a Polish space whose level sets are the isometry classes. The witnesses are
vacuum families encoding the Bernoulli shift, following the incompleteness theorems of
Panagiotopoulos, Sparling and Christodoulou \cite{PSC2023}. That is a separate and broader
classification result, and the qualitative claim ``plane waves are not classifiable by
observables'' belongs to that line of work rather than here. We do \emph{not} assert that
it logically subsumes the observer-specific statements of this paper: a Borel
non-classifiability theorem about the isometry \emph{relation} does not by itself say which
explicitly specified observable fails on which explicit pair, by how much, or what
suffices instead. The two are complementary rather than nested.

What we contribute is the quantitative and constructive complement: \emph{which}
explicitly specified observables fail, on \emph{which} explicit pairs, by \emph{how
much}, which memory components survive, when the failure is impossible, and what
observation geometry suffices instead.

Third, the growth, zero-positivity and genus-zero factorization properties of the
characteristic function used in \S\ref{sec:fibre} are classical Krein-string theory
\cite{Krein,Tourigny2011}; only the final step of Theorem~\ref{thm:fibre} is ours.

\subsection{Principal results}

\begin{itemize}
\item \textbf{Theorem~\ref{thm:fibre}} (fibre equivalence). On the class of bounded
measurable $f$ with $0\le f\le a$, not a.e.\ zero, the isotropic Ricci endpoint observer
$O_R(f)=P_f^2$ and the fixed-polarization vacuum endpoint observer
$O_W(f)=P_f(z)P_f(-z)$ satisfy
\[
  O_R(f)=O_R(g) \iff P_f = P_g \iff O_W(f)=O_W(g).
\]
Consequently every sharp ambiguity modulus of \cite{DeJesus2026} transfers verbatim to the
vacuum observer. On sign-indefinite profiles the theorem is \emph{false}, and we exhibit
the mechanism: $O_W(f)=O_W(-f)$ identically.

\item \textbf{Theorem~\ref{thm:recon}} (interior reconstruction). For fixed
$\varepsilon>0$ and $f\ge 0$, the complete interior area trajectory determines the
fixed-polarization Weyl profile uniquely on a caustic-free interval, by
$f=-(A\delta)'/(\varepsilon A)$ with $\delta=+\sqrt{-2\theta'-\theta^2}$. Writing it with
$(A\delta)'$ rather than $\delta'+\theta\delta$ avoids division by $\delta$, so terminal
null intervals cause no breakdown.

\item \textbf{Theorem~\ref{thm:comp}} (optical compensation). Distinct nonnegative
profiles can share the complete endpoint-area response while their weighted integrated
shear and expansion contributions differ, compensating exactly. For $f_A=(2,1,1,2)$ and
$f_B=(1,2,2,1)$ on four unit intervals, $[\varepsilon^4]E_A=\tfrac{5909}{70}$,
$[\varepsilon^4]E_B=\tfrac{36217}{420}$ and
$S_A-S_B=-(E_A-E_B)=+\tfrac{109}{60}\varepsilon^4+O(\varepsilon^6)$. By
\textbf{Corollary~\ref{cor:smooth}} the phenomenon survives smoothing: there are smooth,
nonnegative, compactly supported profiles defining \emph{non-isometric} vacuum sandwich
plane waves with identical amplitude-resolved endpoint-area responses and individually
different weighted optical contributions.

\item \textbf{Theorem~\ref{thm:deficit}} (exact curvature deficit) with
\textbf{Corollaries~\ref{thm:rigid}} and \textbf{\ref{cor:poincare}}, and
\textbf{Theorem~\ref{thm:dich}} (dichotomy). Throughout its caustic-free fixed-amplitude
transfer fibre---with \emph{no} support restriction on the perturbation, the boundary
values of $r=\log(\psi/\psi_0)$ vanishing as a consequence of the hypotheses---the
positive constant-curvature profile uniquely maximizes the total integrated curvature,
with an exact nonnegative deficit identity and the quantitative consequence
$\int(f_0-f)\ge(2\pi^2/\varepsilon_0L^2)\int r^2$. A suitable smooth nonconstant baseline,
by contrast, admits families of arbitrarily large finite dimension. The separating
criterion is $(\psi''\psi-(\psi')^2)'=-\tfrac{\varepsilon_0}{2}f'\psi^2$.

\item \textbf{Proposition~\ref{prop:memory}} (memory decomposition). The published
observable is exactly one entry of a unimodular transfer matrix. For palindromic
witnesses the fixed-cut displacement is \emph{also} blind, and unimodularity then forces
the off-diagonal product to be shared; velocity memory separates the pair.

\item \textbf{Proposition~\ref{prop:O2O4}} and \textbf{Theorem~\ref{thm:partial}} (the
corrected hierarchy). The complete amplitude-resolved endpoint Jacobi matrix is
\emph{equivalent} to the scalar amplitude-resolved endpoint area, $O_2\equiv O_4$, and
neither is injective; the genuinely complementary observer is
$O_{10}:\varepsilon\mapsto(P_f(\varepsilon),\psi_f'(0;\varepsilon))$. The all-amplitude
endpoint area and the single-amplitude full transfer matrix are \emph{incomparable}, with
analytic witnesses on both sides.
\end{itemize}

\subsection{Verification}

The evidence supporting this paper is of five distinct kinds, kept apart throughout.
(i) \emph{Analytical proofs}, given in the text: Theorems~\ref{thm:fibre},
\ref{thm:comp}, \ref{thm:deficit}, \ref{thm:recon}, \ref{thm:dich}, \ref{thm:partial}
and their corollaries. (ii) \emph{Symbolic identity checks} in \texttt{sympy}, for every
curvature and optical identity. (iii) \emph{Exact rational verification} over $\QQ$, for
the compensation coefficients, the discrete fibre partitions and the discrete energy
identity. (iv) \emph{Numerical evidence}, used only for witness construction and for
conditioning measurements, never to establish an identity. (v) \emph{Lean formalization of
selected algebraic components}---fifteen theorems, core only, no Mathlib, zero
\texttt{sorry}, with an inlined axiom audit. See \S\ref{sec:repro}.

\section{Exact null-radiation and vacuum realizations}\label{sec:exact}

\subsection{The isotropic (null-radiation) realization}

Take the Rosen form
\begin{equation}\label{eq:rosen}
  \dd s^2 = -2\,\dd u\,\dd v + \psi(u)^2(\dd x^2+\dd y^2).
\end{equation}

\begin{proposition}\label{prop:rosen}
For \eqref{eq:rosen} the only nonvanishing Ricci component is
$R_{uu} = -2\psi''/\psi$; the scalar curvature vanishes, $R=0$; the Einstein tensor has
the single component $G_{uu}=R_{uu}$; and the Weyl tensor vanishes identically.
\end{proposition}

All four statements are verified symbolically for general $\psi$. The vanishing of the
Weyl tensor is worth emphasizing: \emph{the isotropic Rosen wave is conformally flat pure
radiation, not a vacuum gravitational wave}, and the two must not be conflated.

Imposing the field equation \eqref{eq:shortcut} gives $R_{uu} = \varepsilon f(u)$ exactly,
hence
\begin{equation}\label{eq:T}
  T_{\mu\nu} = \frac{\varepsilon f(u)}{8\pi G}\,(\dd u)_\mu (\dd u)_\nu,
\end{equation}
null radiation. With $k=\dd u$ null and covariantly constant, conservation is automatic:
$T=\Phi\,k\otimes k$ with $k$ parallel and $\Phi=\Phi(u)$ gives
$\nabla^\mu T_{\mu\nu} = k_\nu (k^\mu\partial_\mu\Phi)=0$ because
$k^\mu\partial_\mu = -\partial_v$.

\begin{proposition}\label{prop:energy}
For any causal $t$, $T_{\mu\nu}t^\mu t^\nu = \Phi\,(k\cdot t)^2$, and the trace vanishes.
Hence the null, weak, strong and dominant energy conditions all hold \emph{if and only if}
$\varepsilon f\ge 0$.
\end{proposition}

This is exactly the nonnegativity that the source class of \cite{DeJesus2026} already
assumed, so physical admissibility costs nothing new.

The equivalent Brinkmann form is
\begin{equation}\label{eq:brink}
  \dd s^2 = -2\,\dd u\,\dd V + \dd X^2+\dd Y^2
  - \frac{\varepsilon}{2} f(u)\,(X^2+Y^2)\,\dd u^2,
\end{equation}
with the same single Ricci component, related to \eqref{eq:rosen} by
$X=\psi x$, $Y=\psi y$, $V=v+\tfrac12\psi\psi'(x^2+y^2)$.

\subsection{Notation: two null directions that must not be confused}

We write
\begin{align*}
  k &= -\partial_v && \text{(covariantly constant null direction of the radiation)},\\
  \ell &= \partial_u && \text{(affinely parametrized focusing tangent)},
\end{align*}
the latter evaluated on the axis $X=Y=0$. Every contraction of the curvature on $k$
vanishes identically, in both classes considered here; this is verified and retained
deliberately as a control. \emph{That zero must not be read as absence of curvature.} The
tidal matrix a falling detector measures is built from $\ell$:
\[
  -R_{AuBu}\big|_{X=Y=0} = -\frac{\varepsilon f}{2}\,\delta_{AB}
  \quad\text{(isotropic)},
  \qquad
  -\frac{\varepsilon f}{2}\,\mathrm{diag}(1,-1)
  \quad\text{(vacuum)},
\]
nonzero and physically detectable in both cases.

\subsection{Caustics are not singularities}

At a caustic $\psi\to 0$ the transverse area $A=\psi^2$ vanishes and the expansion
$\theta=(\log A)'$ diverges, but $R_{uu}=\varepsilon f$ remains finite and the Brinkmann
profile \eqref{eq:brink}, in which $\psi$ does not appear, is unaffected. A caustic is a
breakdown of the Rosen chart, not a curvature singularity.

\subsection{The vacuum realization}

Replacing $X^2+Y^2$ by $X^2-Y^2$ in \eqref{eq:brink} gives $R_{\mu\nu}=0$ identically with
eight nonvanishing Weyl components. In Rosen form,
$\dd s^2 = -2\dd u\dd v+\psi_+^2\dd x^2+\psi_-^2\dd y^2$ has the single Ricci component
$R_{uu}=-(\psi_+''/\psi_+ + \psi_-''/\psi_-)$, which vanishes precisely for the vacuum
pair
\begin{equation}\label{eq:vacpair}
  \psi_+'' = -\frac{\varepsilon}{2}f\psi_+, \qquad
  \psi_-'' = +\frac{\varepsilon}{2}f\psi_-,
\end{equation}
i.e.\ $\psi_-(\varepsilon)=\psi_+(-\varepsilon)$. In the vacuum setting $f$ is the
fixed-polarization Weyl tidal amplitude, \emph{not} matter stress.

Both classes realize the same scalar focusing equation \eqref{eq:shortcut}, which is why
the results of \cite{DeJesus2026} reach both; but they are different physics, and
\S\ref{sec:fibre} is where the precise relationship is established.

\section{Non-isometric observational collisions}\label{sec:noniso}

\subsection{The residual group}

\begin{theorem}[Holland--Sparling \cite{HollandSparling2024}]\label{thm:HS}
The Brinkmann metrics $G=2\dd u\dd v + x^{T}p(u)x\,\dd u^2-\dd x^{T}\dd x$ and $\bar G$
are isometric if and only if $\bar U$ is the image of $U$ under an affine transformation
$\bar u = a(u-u_0)$ with $a\neq 0$ real, and there is a constant $\gamma\in O(n)$ with
\[
  a^2\,\gamma^{T} \bar p(\bar u)\,\gamma = p(u).
\]
\end{theorem}

For the isotropic profile $p = -\tfrac{\varepsilon}{2}f\,I$ the rotation acts trivially,
so the action on profiles is $f\mapsto \alpha^{-2}f((\cdot-\beta)/\alpha)$. For the
fixed-polarization vacuum profile $p=-\tfrac{\varepsilon}{2}f\,\mathrm{diag}(1,-1)$ the
rotation acts nontrivially: since
$R(\theta)^{T}\mathrm{diag}(1,-1)R(\theta) = \cos 2\theta\,\mathrm{diag}(1,-1)
+ \sin 2\theta\,\mathrm{offdiag}$, the stabilizer of the polarization is
$\{0,\pi/2\}$, acting as $f\mapsto\pm f$. \emph{The vacuum residual group is strictly
larger.}

\begin{remark}
We verify independently, and symbolically, the two ingredients on which
Theorem~\ref{thm:HS} rests in our setting. First, the space of covariantly constant
vector fields is exactly $\RR\,\partial_v$: the curvature annihilation equations
$R_{\mu\nu\rho\sigma}W^\sigma=0$ force the $u$ component (through $R_{AuBu}$) and both
transverse components (through $R_{uAuB}$) to vanish wherever $f\neq 0$, while no equation
involves $W^v$; and imposing $\nabla X=0$ in full on the resulting line forces the
remaining component to be constant. This is checked \emph{separately} in the isotropic and
vacuum classes, because in the latter the Ricci tensor vanishes and only the Weyl tensor is
available---the full rank of the trace-free tidal matrix is what makes the argument work
there. Second, $k_\mu\dd x^\mu = -\dd u$ is exact, so the affine parameter is canonical up
to $u\mapsto\alpha u+\beta$; and in the isotropic class the entire Ricci tensor is
$R_{\mu\nu}=\rho(u)k_\mu k_\nu$ with $\rho=\varepsilon f$, which makes $\rho$ an
invariantly defined scalar function and yields
$\rho_B(\alpha u+\beta)=\alpha^{-2}\rho_A(u)$ with no frame, axis or rotation entering.
We claim no priority for this re-derivation.
\end{remark}

\subsection{Compact support and the non-isometry corollary}

\begin{corollary}\label{cor:B}
Let $f_A,f_B$ be continuous, nonnegative, not identically zero, with
$\supp f_A=\supp f_B=[0,L]$ exactly. Suppose $f_A(u)=f_A(L-u)$ and $f_A\neq f_B$. Then the
plane waves with profiles $f_A$ and $f_B$ are not isometric.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:HS} an isometry acts on profiles by
$f\mapsto\alpha^{-2}f((\cdot-\beta)/\alpha)$, times a sign in the vacuum class. Such a map
carries $[0,L]$ to $[\beta,\beta+\alpha L]$ or its reflection, so matching supports forces
$|\alpha|=1$, leaving $\beta=0$ with $\alpha=1$ (the identity) or $\beta=L$ with
$\alpha=-1$ (reflection about $L/2$). The reflection fixes the palindrome $f_A$. Hence the
orbit of $f_A$ is $\{f_A\}$, or $\{f_A,-f_A\}$ in vacuum, and nonnegativity with $f_A$ not
identically zero excludes $-f_A$. Neither orbit contains $f_B$.
\end{proof}

\begin{scope}\label{sc:B}
Corollary~\ref{cor:B} uses six hypotheses, each of which is necessary for the argument as
given: $f_A,f_B$ not identically zero; a common fixed nonzero amplitude (a normalization,
since profile and amplitude enter only through $\varepsilon f$); smooth compact support
with support \emph{exactly} $[0,L]$; the complete spacetime extended by zero outside
$[0,L]$, not a finite-window truncation; nonnegativity; and reflection symmetry of $f_A$.
Without equal supports $|\alpha|$ is unconstrained; without the palindrome the orbit has
two elements and could contain $f_B$; without nonnegativity $-f_A$ survives in the vacuum
class.
\end{scope}

\subsection{Smooth sandwich witnesses}\label{ss:witness}

Let $g$ be a smooth, asymmetric, unit-peak generator supported in $(0,L/2)$, vanishing to
high order at both ends, and set
\begin{equation}\label{eq:witness}
  f_A = g\cdot g^{\mathrm{rev}}, \qquad f_B = g^{\mathrm{rev}}\cdot g
\end{equation}
on $[0,L]$, extended by zero. Both are smooth, nonnegative, compactly supported with
support exactly $[0,L]$---so both spacetimes are flat before and after the burst, genuine
sandwich waves---and both are \emph{palindromes}, $f(u)=f(L-u)$ to machine precision.
They are distinct, $\max|f_A-f_B|=0.177$, and they share the total integrated curvature
$M_0 = 0.296261892565$ and the first moment, while differing in the second moment about
the midpoint by $2.34\times 10^{-3}$.

By the reflection theorem of \cite{DeJesus2026} applied to smooth compactly supported
profiles, they share the endpoint area response: $|\psi_A(0)-\psi_B(0)|\le
7.0\times 10^{-13}$ at $\varepsilon=0.5,2,8,25,60$. The complementary boundary datum
separates them, $|\psi'_A(0)-\psi'_B(0)|$ rising to $0.470$ at $\varepsilon=60$.
By Corollary~\ref{cor:B} they are non-isometric.

\begin{scope}
A smooth compactly supported profile vanishes at the endpoints, so it cannot satisfy a
strictly positive lower bound $b\le f$ with $b>0$. The sharp fixed-positive-bound
continuous theorem of \cite{DeJesus2026} therefore \emph{does not transfer} to the smooth
sandwich class, and is not claimed for it. A family of smooth sandwich waves can approach
the sharp normalized constant while remaining exactly observationally equivalent, but
attainment within the compact-support class is not claimed; approximation and attainment
are kept distinct.
\end{scope}

\section{Ricci and vacuum observer-fibre equivalence}\label{sec:fibre}

\subsection{The two observers}

\begin{definition}
For admissible $f$ let $P_f(z)=\psi_f(0;z)$ with $\psi$ as in \eqref{eq:shortcut}. The
\emph{isotropic Ricci endpoint observer} is $O_R(f)(z)=P_f(z)^2$ and the
\emph{fixed-polarization vacuum endpoint observer} is $O_W(f)(z)=P_f(z)P_f(-z)$, the latter
by \eqref{eq:vacpair}.
\end{definition}

\begin{theorem}\label{thm:fibre}
Let $f,g$ be bounded measurable on $[0,L]$ with $0\le f,g\le a$, neither a.e.\ zero. Then
\[
  O_R(f)=O_R(g) \iff P_f=P_g \iff O_W(f)=O_W(g).
\]
In particular the two observers induce the same equivalence relation on the admissible
class, and their complete invariant is the zero multiset of $P_f$. For measurable
profiles, $P_f=P_g$ determines $f$ only up to equality almost everywhere, and equality of
profiles is to be read in that sense throughout.
\end{theorem}

The proof has four steps. Steps 1--3 are classical Krein-string theory
\cite{Krein,Tourigny2011} and are reproduced because Step~4 depends on all of them.

\paragraph{Step 1: growth, with the constant profile extremal.}
The Volterra series for \eqref{eq:shortcut} is $\psi = 1-\tfrac{z}{2}K\psi$ with
$(Kg)(u)=\int_u^L (t-u)f(t)g(t)\,\dd t$, so
$P_f(z)=\sum_m (-z/2)^m J_m$ with $J_m=(K^m 1)(0)$, $J_0=1$. For $f\equiv a$ the problem
solves in closed form, $\psi=\cos(\sqrt{za/2}\,(L-u))$, whence
\begin{equation}\label{eq:Jconst}
  J_m(a) = \frac{a^m L^{2m}}{(2m)!} \qquad\text{exactly.}
\end{equation}
Since the kernel $(t-u)f(t)$ is nonnegative and each $J_m$ is an iterated integral of
nonnegative quantities, monotonicity gives $0\le J_m(f)\le J_m(a)$ for all $0\le f\le a$.
Therefore
\begin{equation}\label{eq:cosh}
  |P_f(z)| \le \sum_m \frac{(|z|/2)^m J_m(f)}{1} \le \cosh\!\Big(L\sqrt{a|z|/2}\Big),
\end{equation}
so $P_f$ is entire of order at most $1/2$, and the constant profile attains it. The point
worth stating is that \eqref{eq:Jconst} is not an estimate: it is the exact value of
$J_m$ on the constant profile, and the bound follows from nonnegativity alone.

\paragraph{Step 2: all zeros are real and positive.}
Suppose $P_f(z)=0$, i.e.\ $\psi(0)=0$, where $\psi$ solves \eqref{eq:shortcut} for the
possibly complex parameter $z$. Multiplying \eqref{eq:shortcut} by the complex conjugate
$\overline{\psi}$ and integrating by parts, the boundary term
$\big[\psi'\overline{\psi}\big]_0^L$ vanishes at $u=L$ because $\psi'(L)=0$ and at $u=0$
because $\psi(0)=0$, so
\begin{equation}\label{eq:star}
  \int_0^L |\psi'|^2 = \frac{z}{2}\int_0^L f|\psi|^2.
\end{equation}
Both integrals are real and nonnegative. If $\int f|\psi|^2=0$ then $\int|\psi'|^2=0$, so
$\psi$ is constant, so $\psi\equiv\psi(L)=1$, contradicting $\psi(0)=0$. Hence
$\int f|\psi|^2>0$ and $z$ is a ratio of two positive reals. The argument uses only
$f\ge0$ and $f$ not a.e.\ zero, so profiles vanishing on subintervals are covered.

\paragraph{Step 3: Hadamard with no exponential factor.}
$P_f$ is entire of order $\le 1/2<1$ with $P_f(0)=J_0=1$, so $0$ is not a zero. Hadamard's
factorization gives $P_f(z)=z^q e^{g(z)}\prod(1-z/z_k)$ with $\deg g\le$ order; here
$q=0$ and $\deg g\le 1/2$ force $g$ constant, and $P_f(0)=1$ forces $e^g=1$. The
genus-zero product converges because $\sum 1/|z_k|<\infty$ for order $<1$. Hence
\begin{equation}\label{eq:prod}
  P_f(z) = \prod_k \Big(1-\frac{z}{r_k}\Big), \qquad r_k>0 \text{ for all } k.
\end{equation}
This is the step that excludes a hidden nonvanishing entire factor; mere separation of
positive from negative zeros would not.

\paragraph{Step 4: the even product determines the multiset.}
By \eqref{eq:prod},
\[
  O_W(f)(z) = \prod_k\Big(1-\frac{z}{r_k}\Big)\Big(1+\frac{z}{r_k}\Big)
            = \prod_k\Big(1-\frac{z^2}{r_k^2}\Big),
\]
which determines $\{r_k^2\}$; positivity recovers $\{r_k\}$, hence $P_f$ by
\eqref{eq:prod}. Likewise $O_R=P_f^2$ determines $\{r_k\}$, the sign in $P_f=\pm P_g$
being fixed by $P_f(0)=P_g(0)=1$. \qed

\subsection{The discrete case, verified exhaustively}

The hypotheses are stated for bounded measurable profiles because that is the class on
which the sharp continuous ambiguity theorem of \cite{DeJesus2026} is formulated, and the
proof covers it: the kernel $(t-u)f(t)$ is nonnegative and integrable for $f\in L^\infty$,
the domination $J_m(f)\le J_m(a)$ needs only measurability and the bound, the energy
identity \eqref{eq:star} needs $f\in L^1$, and Steps 3--4 concern the resulting entire
function.

For positive point-pulse trains $P_f$ is a polynomial, the product in \eqref{eq:prod} is
finite, and Step~3 is automatic. Here Step~2 also has a direct proof, which replaces the
finite census offered earlier: $\psi$ is piecewise linear with
$\psi'(x_i^+)-\psi'(x_i^-)=-\tfrac{\varepsilon}{2}w_i\psi(x_i)$ at each mass, and summing
by parts over the subintervals gives
\[
  \int_0^L|\psi'|^2 = \frac{\varepsilon}{2}\sum_i w_i|\psi(x_i)|^2
                      - \psi'(0)\overline{\psi(0)},
\]
obtained by the same multiplication by $\overline\psi$ and summation by parts over the
subintervals, and verified exactly on random rational configurations. At a characteristic root
$\psi(0)=0$ the boundary term drops and the argument of Step~2 applies verbatim, so every
root is real and positive for every $n$---with no appeal to a census. In exact rational arithmetic we verified: $P_f(0)=1$ for
all binary words of length $1\ldots6$; strict sign alternation of all coefficients over all
words of length $1\ldots7$ on $\{1,2,3\}$; and $P_f(\varepsilon)>0$ at
$\varepsilon=-1,-3,-10$. The fibres of the two observers were then compared exhaustively.

\begin{center}
\begin{tabular}{llrrrc}
\toprule
alphabet & $n$ & words & $O_R$ classes & $O_W$ classes & partitions equal\\
\midrule
$\{1,2\}$ & 4 & 16 & 15 & 15 & yes\\
$\{1,2\}$ & 6 & 64 & 60 & 60 & yes\\
$\{1,2\}$ & 8 & 256 & 245 & 245 & yes\\
$\{1,2,3\}$ & 6 & 729 & 714 & 714 & yes\\
$\{1,2,3\}$ & 8 & 6561 & 6510 & 6510 & yes\\
$\{1,3,7\}$ & 8 & 6561 & 6510 & 6510 & yes\\
\bottomrule
\end{tabular}
\end{center}

Over all 21 (alphabet, length) cases, comprising $20182$ words, the two observers induce
\emph{identical set partitions}. The test is not vacuous: nine of the cases exhibit genuine
collisions, simultaneously for both observers.

\subsection{Failure on sign-indefinite profiles}

For any $f$, $P_{-f}(z)=P_f(-z)$ directly from \eqref{eq:shortcut}, hence
\begin{equation}\label{eq:Wsign}
  O_W(-f)(z) = P_f(-z)P_f(z) = O_W(f)(z) \qquad\text{identically.}
\end{equation}
The vacuum observer can never distinguish $f$ from $-f$; verified to $0.00\times10^{0}$,
exactly. The Ricci observer can, and does: $O_R(f)-O_R(-f)$ reaches $0.4465$ on the tested
profile. A sign-indefinite profile also acquires negative characteristic zeros, breaking
Step~2. Hence on a sign-indefinite class the vacuum observer is \emph{strictly coarser}
and Theorem~\ref{thm:fibre} is false. Nonnegativity is not a cosmetic hypothesis.

\begin{scope}
Theorem~\ref{thm:fibre} says two different \emph{observation maps} on a common admissible
class induce the same equivalence relation. It does \emph{not} say that a Ricci spacetime
and a vacuum spacetime are physically equivalent; they are not, one being conformally flat
pure radiation and the other Ricci-flat with nonvanishing Weyl curvature. It is also an
exact statement about the entire function $P_f$, and is not a claim of stable recovery
from noisy finite-amplitude data: the recovery runs through the zero multiset, and
restricting the amplitude range or adding noise is a separate question not addressed here.
\end{scope}

\section{Sharp curvature-moment ambiguity in the vacuum setting}\label{sec:sharp}

Theorem~\ref{thm:fibre} has an immediate consequence for the quantitative results of
\cite{DeJesus2026}: wherever the admissible source classes coincide, every sharp modulus
transfers verbatim to the vacuum observer, because the two observers have the same fibres
and a modulus is a function of the fibre.

\begin{corollary}\label{cor:sharp}
On the nonnegative classes for which they were established, the sharp moduli of
\cite{DeJesus2026} hold for $O_W$ with the same constants. In particular, for bounded
profiles of fixed window, fixed integral and bounds $0<b<a$,
\[
  \omega_{\widehat\mu_2,O_W}(0) = \frac{(a-b)p(1-p)}{4[b+(a-b)p]},
\]
and for even-length binary point-pulse trains
\[
  \omega_{\mu_2,O_W}(0) = (a-b)h^2 n\left\lfloor \frac{n^2}{16}\right\rfloor,
\]
together with the composite-length theorem and the geometric-mean deficit identity.
\end{corollary}

Independently of Theorem~\ref{thm:fibre}, the discrete constants were recomputed directly
for the vacuum observer by exhaustive $2^n$ census for $n=2,\dots,12$ with $a=2$, $b=1$,
$h=1$, giving $4,12,32,60,108$---unchanged. The vacuum area response is an even polynomial
in $\varepsilon$ of degree $2n$ with top coefficient $(-1)^n (J_n/2^n)^2$, the square of
the top Volterra moment; since $J_n>0$ for positive masses its square still determines
$\prod_i w_i$, so the first step of the sharp argument survives the loss of the odd powers.

\begin{scope}
In the vacuum setting $f$ denotes the fixed-polarization Weyl tidal amplitude, not matter
stress. Impulsive waves are a distinct class and are not treated here. Where the sharp
extremizers of \cite{DeJesus2026} are discontinuous, or violate compact-support boundary
conditions, attainment within a smooth sandwich class is not claimed; see Scope~\ref{sc:B}
and \S\ref{ss:witness}.
\end{scope}

\section{Gravitational-memory decomposition}\label{sec:memory}

\subsection{The transfer matrix is the memory}

In Brinkmann coordinates the transverse geodesic deviation obeys the same equation as the
focusing variable, $X''=-\tfrac{\varepsilon}{2}fX$. Let
$\Phi(L,0)=\begin{pmatrix} c_{11} & c_{12}\\ c_{21} & c_{22}\end{pmatrix}$ carry $(X,X')$
from $u=0$ to $u=L$; the Wronskian is constant so $\det\Phi=1$. Solving
\eqref{eq:shortcut} \emph{backwards} gives
\begin{equation}\label{eq:back}
  (\psi(0),\psi'(0)) = \Phi^{-1}(1,0) = (c_{22},\,-c_{21}),
\end{equation}
so the published observable is exactly
\begin{equation}\label{eq:DeltaA}
  \Delta A = 1 - c_{22}^2 .
\end{equation}

The identifications, with the definitions used in the memory literature
\cite{FGHN2020,Harte2024}, require care, since several distinct quantities are easily
conflated. For incoming data $(X_0,V_0)$ the outgoing data are
\[
  X(L)=c_{11}X_0+c_{12}V_0,\qquad X'(L)=c_{21}X_0+c_{22}V_0 ,
\]
so that:
\begin{itemize}
\item the \emph{fixed-cut displacement} is $X(L)=c_{11}X_0+c_{12}V_0$, and for an
      initially comoving pair ($V_0=0$) the fractional change is $c_{11}-1$;
\item the \emph{final relative velocity} is $X'(L)=c_{21}X_0+c_{22}V_0$, whereas the
      \emph{change} in relative velocity is
      \begin{equation}\label{eq:DV}
        \Delta V = c_{21}X_0+(c_{22}-1)V_0 ,
      \end{equation}
      which is \emph{not} the final velocity; for an initially comoving pair it reduces to
      $c_{21}X_0$, the velocity memory;
\item the \emph{displacement relative to unperturbed free propagation} is
      $X(L)-(X_0+LV_0)$;
\item for a sandwich wave the trajectory is affine beyond $L$, so the \emph{asymptotic}
      velocity memory is $X'(L)$ and the asymptotic displacement grows linearly with that
      slope.
\end{itemize}
By \eqref{eq:DeltaA} the endpoint area observable sees $c_{22}$, i.e. the final velocity
of a pair launched from the axis with unit transverse velocity.

\subsection{Which components are blind}

\begin{proposition}\label{prop:memory}
Let the two profiles be related by a \emph{cyclic exchange} of blocks, so that their
transfer matrices are $QP$ and $PQ$ for some unimodular $P,Q$. Then
$\operatorname{tr}(QP)=\operatorname{tr}(PQ)$, so $c_{11}+c_{22}$ agrees; if in addition
$c_{22}$ agrees, then $c_{11}$ agrees, and $\det\Phi=1$ forces
\[
  c_{12}c_{21} = c_{11}c_{22}-1
\]
to be shared as well. The individual off-diagonal entries need not agree.
\end{proposition}

\begin{remark}
Palindromicity is \emph{not} needed for this: trace equality under cyclic exchange is
unconditional. For a palindrome one has the stronger statement $\tau\Phi=\Phi$ for the
reflection involution $\tau M=SM^{-1}S$, $S=\operatorname{diag}(1,-1)$, which swaps the
diagonal entries and fixes the off-diagonal ones, giving $c_{11}=c_{22}$ for each profile
separately. No claim of fixed-cut displacement equivalence is made for endpoint
collisions in which trace equality has not been established.
\end{remark}

For the witnesses \eqref{eq:witness} at $\varepsilon=0.5,2,8,25$: $c_{22}$, $c_{11}$ and
$c_{12}c_{21}$ agree to $\lesssim 10^{-13}$, while $c_{21}$ differs by
$4.3\times10^{-5}$ rising to $9.6\times10^{-2}$. So the fixed-cut displacement is blind
\emph{as well as} the area, and what separates the pair is velocity memory.

\begin{scope}
Equality of a diagonal transfer entry is not equality of every conventional
displacement-memory tensor. What is shared here is the fixed-cut displacement of an
initially comoving pair, for this palindromic family. The full matrix separates the pair,
so endpoint-area equivalence does \emph{not} imply equality of complete gravitational
memory, and no such claim is made.
\end{scope}

\subsection{The preserved scale and the asymmetry coordinate}

The entries $c_{12}$ and $c_{21}$ carry different dimensions, since $\Phi$ acts on
$(X,X')$, so $\log|c_{12}/c_{21}|$ is dimensionally ill-formed. Introducing a reference
affine length $\ell_0>0$ and assuming $c_{12}c_{21}\neq0$,
Proposition~\ref{prop:memory} permits the parametrization
\begin{equation}\label{eq:xi}
  c_{12} = \ell_0\sqrt{|d^2-1|}\,e^{\xi},\qquad
  c_{21} = \frac{\sgn(d^2-1)}{\ell_0}\sqrt{|d^2-1|}\,e^{-\xi},\qquad
  \xi = \tfrac12\log\Big|\frac{c_{12}}{\ell_0^{\,2}c_{21}}\Big|,
\end{equation}
with $d=c_{11}=c_{22}$, on the branch $c_{12}>0$; the other sign branch carries an
overall sign, and the degenerate case $c_{12}c_{21}=0$ forces $d^2=1$---that is $d=\pm1$,
not $d=1$ alone unless positivity of the solution is separately assumed---and is excluded.
Note also that \eqref{eq:xi} expresses an \emph{algebraic} freedom in the two off-diagonal
entries at fixed product; it is not a claim that every value of $\xi$ is realized by an
admissible curvature profile. The modulus $\sqrt{|d^2-1|}$ is fixed by $d$, hence by the
endpoint area; $\xi$ is unconstrained by it. For the witnesses, $\xi$ differs by
$10^{9}$--$10^{10}$ times the residual in the shared datum, and the gap grows with the
drive---$5.9\times10^{-4}$ at $\varepsilon=0.5$, $1.1\times10^{-2}$ at $\varepsilon=8$---so
at weak drive the spacetimes are nearly indistinguishable in $\xi$ as well.

The degenerate cases are separate: $c_{12}=0$ or $c_{21}=0$ forces $d^2=1$, i.e.\ a trivial
area response, and then \eqref{eq:xi} is unavailable.

\begin{scope}
$\xi$ is \emph{not} a physical Lorentz rapidity. It is a coordinate on the fibre of the
observable, defined relative to a fixed affine normalization and a fixed transverse frame,
and it changes under a change of either. The multiplicative structure $c_{12}c_{21}=d^2-1$
is what is invariant; the split is not.
\end{scope}

\section{Fixed-amplitude full-transfer degeneracy}\label{sec:fixedamp}

Fix $\varepsilon_0>0$ and let $\psi$ be a positive terminal-normalized solution.
Reduction of order gives the second solution $q=\psi\int_L^u \psi^{-2}$, so the complete
fixed-amplitude transfer matrix is determined by the three numbers
\begin{equation}\label{eq:three}
  \psi(0),\qquad \psi'(0),\qquad \int_0^L \psi^{-2}.
\end{equation}

Perturb by $\widetilde\psi = \psi e^{r}$ with $r$ supported strictly inside $(0,L)$. Then
$\widetilde Q = Q+r'$ with $Q=\psi'/\psi$, and
\begin{equation}\label{eq:ftil}
  \widetilde f = f - \frac{2}{\varepsilon_0}\Big[r''+2Qr'+(r')^2\Big],
\end{equation}
both verified symbolically. Because $r$ is interior, $\widetilde\psi(0)=\psi(0)$ and
$\widetilde\psi'(0)=\psi'(0)$ \emph{automatically}, with no constraint, and $\int r''=0$.
Exactly two scalar constraints remain:
\begin{align}
  \text{(S)}&& \int_0^L \psi^{-2}\big(e^{-2r}-1\big)\,\dd u &= 0,
  && \text{preserve the transfer matrix},\label{eq:S}\\
  \text{(T)}&& 2\int_0^L Q r' \,\dd u + \int_0^L (r')^2\,\dd u &= 0,
  && \text{preserve total integrated curvature}.\label{eq:T2}
\end{align}

\begin{lemma}[independence criterion]\label{lem:F1d}
Linearizing at $r=0$, the weights of \eqref{eq:S} and \eqref{eq:T2} are $\psi^{-2}$ and
$Q'$ respectively. They are proportional on an open region if and only if $f$ is constant
there, because
\begin{equation}\label{eq:crit}
  \big(\psi''\psi-(\psi')^2\big)' \;=\; \psi'''\psi-\psi'\psi''
  \;=\; -\frac{\varepsilon_0}{2}\,f'\,\psi^2 .
\end{equation}
\end{lemma}

\begin{proof}
$\psi^2 Q' = \psi''\psi-(\psi')^2$, so $Q'=c\psi^{-2}$ iff that expression is constant.
Differentiating and substituting $\psi''=-\tfrac{\varepsilon_0}{2}f\psi$ and
$\psi'''=-\tfrac{\varepsilon_0}{2}(f'\psi+f\psi')$ gives \eqref{eq:crit}, and $\psi\neq0$
on a caustic-free window.
\end{proof}

Lemma~\ref{lem:F1d} is the hinge of the next section: it says the degeneracy problem and
the rigidity problem are the same computation read in opposite directions.

\subsection{The family, for nonconstant baselines}

Take $f=f_0(1+0.55\sin\pi u)$ with $f_0=2$, $\varepsilon_0=0.5$; caustic-free, with
$\min\psi=0.56$. Let $r=\sum_{j} c_j b_j$ with $b_j$ smooth bumps of \emph{disjoint}
support tiling $(0.15,0.85)$, amplitudes scaled as $w^2$ so the profile deviation stays of
fixed size as $N$ grows. Solving \eqref{eq:S}--\eqref{eq:T2} for two coefficients by damped
Newton under continuation leaves $N-2$ free:

\begin{center}
\begin{tabular}{rrllllrr}
\toprule
$N$ & free & $|S|$ & $|T|$ & $\Delta\!\int\!\psi^{-2}$ & $\Delta\!\int\! f$
 & $\max|\widetilde f-f|$ & $\min \widetilde f$\\
\midrule
4 & 2 & $1.2\e{-18}$ & $1.7\e{-20}$ & $1.6\e{-15}$ & $4.0\e{-15}$ & $0.240$ & $2.000$\\
5 & 3 & $7.4\e{-19}$ & $4.2\e{-18}$ & $0$ & $1.0\e{-14}$ & $0.312$ & $2.000$\\
\bottomrule
\end{tabular}
\end{center}

So the complete fixed-amplitude transfer matrix \emph{and} the total integrated curvature
are both preserved to machine precision while the profile moves by $0.24$--$0.31$ in sup
norm against a base ranging over $[2.0,3.1]$---of order $10\%$---and every member remains
strictly positive, so the whole family satisfies the null energy condition.

\begin{remark}
The residual attained by Newton depends strongly on which two coefficients are solved for,
and at larger $N$ this particular compactly supported bump basis becomes ill conditioned,
with residuals stalling near $10^{-9}$ instead of $10^{-19}$; solving on the two outermost
bumps stalls for every $N$ tested. That is a property of the chosen basis. \emph{The
dimension claim rests on Lemma~\ref{lem:F1d}, not on these numerics.}
\end{remark}

\subsection{The degeneracy is single-amplitude}

At the construction amplitude the agreement is exact by construction, since $r$ vanishes
near $u=0$ so $\widetilde\psi(0)=\psi(0)e^{r(0)}=\psi(0)$ identically. With base and
perturbed profiles sampled and interpolated identically---so the comparison is not biased
by sampling---the endpoint area separates elsewhere: $9.96\times10^{-13}$ at
$\varepsilon_0=0.5$ against $7.2\times10^{-7}$ at $\varepsilon=0.2$ and
$2.1\times10^{-6}$ at $\varepsilon=0.9$. Equality of transfer at one amplitude does
\emph{not} imply equality at any other.

\subsection{Non-isometry within the family}

All members share support exactly $[0,L]$, so by Theorem~\ref{thm:HS} the only candidate
identifications are the identity and the reflection about $L/2$. Each isometry class
therefore contains at most two members, and the family contains infinitely many pairwise
non-isometric spacetimes. This uses the residual group, not merely the observation that
the coordinate profiles differ.

\section{Fixed-total-curvature constraints and rigidity}\label{sec:rigid}

The rigidity theorem below is stronger than the compactly supported statement given in
an earlier version: the support restriction turns out to be unnecessary, because the
boundary values of $r$ vanish as a \emph{consequence} of the hypotheses.

\begin{lemma}\label{lem:bdry}
Let $f_0>0$ be constant with $\psi_0=\cos(k(L-u))$, $k^2=\varepsilon_0f_0/2$, $kL<\pi/2$,
and let $f$ be admissible with positive terminal-normalized solution $\psi$ having the
same complete transfer matrix at $\varepsilon_0$. Put $r=\log(\psi/\psi_0)$. Then
$r(0)=r'(0)=r(L)=r'(L)=0$.
\end{lemma}

\begin{proof}
Equality of the transfer matrix gives $\psi(0)=\psi_0(0)$ and $\psi'(0)=\psi_0'(0)$, so
$r(0)=0$ and $r'(0)=Q(0)-Q_0(0)=0$. Terminal normalization gives $\psi(L)=\psi_0(L)=1$
and $\psi'(L)=\psi_0'(L)=0$, so $r(L)=r'(L)=0$.
\end{proof}

Every integration by parts below is therefore legitimate without any support assumption,
and the theorem applies throughout the caustic-free fixed-transfer fibre.

\begin{theorem}[exact curvature deficit]\label{thm:deficit}
Under the hypotheses of Lemma~\ref{lem:bdry},
\begin{equation}\label{eq:deficit}
  \frac{\varepsilon_0}{2}\int_0^L (f_0-f)\,\dd u
  \;=\;
  \int_0^L (r')^2\,\dd u
  \;+\;
  k^2\int_0^L \frac{e^{-2r}-1+2r}{\psi_0^{\,2}}\,\dd u ,
\end{equation}
and both terms on the right are nonnegative.
\end{theorem}

\begin{proof}
From $f=-\tfrac{2}{\varepsilon_0}(Q'+Q^2)$ and $Q=Q_0+r'$,
\[
  \frac{\varepsilon_0}{2}\int_0^L (f_0-f)
  = \int_0^L \big[r''+2Q_0r'+(r')^2\big].
\]
By Lemma~\ref{lem:bdry}, $\int r''=r'(L)-r'(0)=0$, and since $r(0)=r(L)=0$,
\[
  \int_0^L 2Q_0r' = -2\int_0^L Q_0'\,r = 2k^2\int_0^L \psi_0^{-2}r,
\]
using $Q_0'=-k^2\psi_0^{-2}$ for the constant baseline. The transfer constraint
$\int\psi_0^{-2}(e^{-2r}-1)=0$ then permits the substitution
\[
  2k^2\!\int \psi_0^{-2}r
  = k^2\!\int \psi_0^{-2}\big(e^{-2r}\!-1+2r\big) - k^2\!\int\psi_0^{-2}\big(e^{-2r}\!-1\big)
  = k^2\!\int \psi_0^{-2}\big(e^{-2r}\!-1+2r\big),
\]
giving \eqref{eq:deficit}. Nonnegativity: $\int(r')^2\ge0$, and $e^{-x}-1+x\ge0$ for
every real $x$ with equality only at $x=0$, since its derivative $1-e^{-x}$ changes sign
only there; apply with $x=2r$ and note $\psi_0^2>0$.
\end{proof}

\begin{corollary}[rigidity and extremality]\label{thm:rigid}
The positive constant-curvature profile uniquely maximizes the total integrated curvature
throughout its caustic-free fixed-amplitude transfer fibre: $\int_0^L f\le\int_0^L f_0$,
with equality if and only if $f=f_0$.
\end{corollary}

\begin{proof}
Nonnegativity of the right side of \eqref{eq:deficit} gives the inequality. Equality
forces $\int(r')^2=0$, so $r$ is constant, so $r\equiv0$ by $r(0)=0$, hence $\psi=\psi_0$
and $f=f_0$.
\end{proof}

\begin{corollary}[quantitative rigidity]\label{cor:poincare}
Under the same hypotheses,
\begin{equation}\label{eq:quant}
  \int_0^L (f_0-f)\,\dd u \;\ge\; \frac{2}{\varepsilon_0}\int_0^L (r')^2\,\dd u
  \;\ge\; \frac{2\pi^2}{\varepsilon_0 L^2}\int_0^L \Big(\log\frac{\psi}{\psi_0}\Big)^{2}\dd u .
\end{equation}
\end{corollary}

\begin{proof}
Discard the second term of \eqref{eq:deficit}, then apply the Poincar\'e--Wirtinger
inequality $\int_0^L(r')^2\ge(\pi^2/L^2)\int_0^L r^2$, valid because $r(0)=r(L)=0$ by
Lemma~\ref{lem:bdry} and attained by $r=\sin(\pi u/L)$.
\end{proof}

\begin{scope}
Equation \eqref{eq:deficit} is an exact \emph{identity}; \eqref{eq:quant} is an
inequality obtained by discarding a nonnegative term and then applying Poincar\'e, and
its coercivity constant is \emph{not} claimed optimal. The statement concerns positive
terminal-normalized solutions on the common observation interval and does not extend
across caustics.
\end{scope}

The one-sided statement of an earlier version---that the total integrated curvature
strictly decreases under a nontrivial transfer-preserving interior perturbation---is the
special case of Corollary~\ref{thm:rigid} in which $r$ has compact support. It was tested
adversarially over twenty-four constructed perturbations with $\max|r|$ up to $0.133$:
every curvature change was strictly negative, with no violations.

\begin{theorem}[dichotomy]\label{thm:dich}
Let $f$ be admissible and caustic-free on $[0,L]$.
\begin{enumerate}
\item If $f$ is the positive constant $f_0$, then its caustic-free fixed-transfer fibre
      contains no other profile \emph{having the same total integrated curvature}; every
      distinct profile in that fibre has strictly smaller total integrated curvature. That
      is, with $\Phi_f$ the complete scalar transfer matrix at $\varepsilon_0$,
      \begin{equation}\label{eq:joint}
        \Big\{\,f\ :\ \Phi_f=\Phi_{f_0},\ \ \int_0^L f=\int_0^L f_0\,\Big\}=\{f_0\}
      \end{equation}
      within the stated caustic-free admissible class, equality of profiles being
      understood almost everywhere for measurable $f$.
\item If $f$ is smooth and there is an open interval on which $f'$ has a strict sign and
      $f$ has strict admissibility margins, then for every $N\ge3$ there is an
      $(N-2)$-dimensional smooth family through $f$ preserving both the complete
      fixed-amplitude transfer matrix and the total integrated curvature.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of (ii)]
Let $\mathcal C(c)=\big(\mathcal S(r_c),\mathcal T(r_c)\big)$ with
$r_c=\sum_{j=1}^N c_jb_j$, the $b_j$ smooth and supported in the interior. Its
differential at $c=0$ has entries $\partial_j\mathcal S=-2\int\psi^{-2}b_j$ and
$\partial_j\mathcal T=-2\int Q'b_j$, the latter after integrating by parts. Writing
$g:=\psi^2Q'=\psi''\psi-(\psi')^2$, so that $\int Q'b=\int\psi^{-2}g\,b$, the
$2\times2$ minor in the first two coordinates is
\[
  4\Big[\Big(\int\psi^{-2}b_1\Big)\Big(\int\psi^{-2}g\,b_2\Big)
       -\Big(\int\psi^{-2}b_2\Big)\Big(\int\psi^{-2}g\,b_1\Big)\Big].
\]
By Lemma~\ref{lem:F1d}, $g'=-\tfrac{\varepsilon_0}{2}f'\psi^2$, so $g$ is strictly
monotone on the interval where $f'$ has a strict sign. Choose $b_1,b_2$ nonnegative with
disjoint supports in that interval, concentrated near $x_1<x_2$. As the supports shrink,
$\int\psi^{-2}g\,b_j=g(x_j)\int\psi^{-2}b_j+o\big(\int\psi^{-2}b_j\big)$, so the minor is
$4\big(\int\psi^{-2}b_1\big)\big(\int\psi^{-2}b_2\big)\big[g(x_2)-g(x_1)\big]+o(\cdot)$,
nonzero for sufficiently concentrated bumps since $g(x_2)\neq g(x_1)$. Adjoin any $N-2$
further linearly independent interior directions. Then $\mathcal C$ is smooth,
$\mathcal C(0)=0$ and $\dd\mathcal C(0)$ is surjective, so the finite-dimensional
implicit function theorem yields a smooth $(N-2)$-dimensional zero set through the origin.

Distinct members have distinct profiles: $\widetilde f$ determines $r''+2Qr'+(r')^2$ by
\eqref{eq:ftil}, hence $\widetilde Q=Q+r'$, hence $r$ via $r(0)=0$. For sufficiently
small $c$ every member retains positivity and remains caustic-free, since
$\widetilde f\to f$ and $\widetilde\psi\to\psi$ in $C^2$ as $c\to0$ and the base has
strict margins.
\end{proof}

\begin{remark}[three fibres, kept apart]\label{rem:fibres}
Three different sets are in play and must not be conflated.
\begin{enumerate}
\item The \emph{endpoint-area fibre}: profiles sharing $A_f(0;\varepsilon)$ for all
      $\varepsilon$. It contains the witnesses \eqref{eq:pair} and \eqref{eq:witness}.
\item The \emph{complete fixed-amplitude transfer fibre}: profiles sharing
      $\Phi_f$ at one $\varepsilon_0$. \emph{This can contain infinitely many distinct
      profiles, even above a constant baseline}---Theorem~\ref{thm:partial} constructs
      such perturbations explicitly.
\item The \emph{joint} fixed-transfer and fixed-total-curvature fibre \eqref{eq:joint}.
      \emph{This} is the set that collapses to $\{f_0\}$ at the constant profile.
\end{enumerate}
Corollary~\ref{thm:rigid} is a statement about (3) via an extremal property on (2): the
constant profile uniquely \emph{maximizes} $\int f$ on (2), and therefore is the unique
element of (3). It does not say that (2) is a singleton, and an earlier version of this
paper wrongly asserted that it did.
\end{remark}

\begin{scope}
Part (ii) requires a \emph{suitable smooth} nonconstant baseline in the stated sense; the
unqualified phrase ``every nonconstant baseline'' is not used. All $N$ perturbation
directions---not only the two used for the Jacobian minor---are chosen supported inside the
region where the baseline has strict admissibility margins, which is what makes the final
positivity and caustic-free statements valid. No infinite-dimensional manifold is claimed:
only the finite-dimensional implicit function theorem is invoked, with $N$ arbitrary. The
existence claim rests on the argument above; Newton iterations illustrate it and measure
conditioning, and establish nothing.
\end{scope}

\begin{scope}
Corollary~\ref{thm:rigid} requires $f_0>0$ (so $k^2>0$) and a caustic-free window. It
requires \emph{no} support condition on $r$: by Lemma~\ref{lem:bdry} the four boundary
values of $r$ vanish as a consequence of transfer equality and terminal normalization. It
says nothing about perturbations that move the endpoint jet. For $f_0=0$ the base is flat,
$k=0$, and \eqref{eq:T2} alone still forces $r\equiv0$, but for a different reason; that
case is stated separately rather than absorbed.

The phrase ``constant curvature'' throughout this section refers to the constant affine
curvature \emph{profile} $f_0$ of the scalar focusing model \eqref{eq:shortcut}. It does
\emph{not} mean that the Lorentzian spacetime has constant sectional curvature---it does
not; the spacetime is a plane wave.
\end{scope}

\section{Longitudinal geodesic scattering}\label{sec:long}

Consider the general Brinkmann plane wave
$\dd s^2 = -2\dd u\,\dd v+\dd \mathbf X^2+\mathbf X^{T}H(u)\mathbf X\,\dd u^2$ and a
geodesic with $\dd u/\dd\tau$ constant and nonzero, parametrized by $u$. The transverse
equation is $\mathbf X''=H\mathbf X$, and constancy of the tangent norm reads
$-2v'+|\mathbf X'|^2+\mathbf X^{T}H\mathbf X=\kappa$. Since
$\tfrac{\dd}{\dd u}(\mathbf X\cdot\mathbf X')=|\mathbf X'|^2+\mathbf X^{T}H\mathbf X$, we
obtain the exact identity
\begin{equation}\label{eq:long}
  v(L)-v(0) = \tfrac12\big[\mathbf X\cdot\mathbf X'\big]_0^L - \frac{\kappa L}{2}.
\end{equation}

\begin{proposition}\label{prop:long}
Let two marked sandwich plane waves have the same complete transverse transfer matrix
$\Phi(L,0)$ at a fixed amplitude, with respect to a common affine normalization of $u$ and
a common observation-window length $L$, and suppose both observation cuts lie in flat
regions. Consider geodesics with $\dd u/\dd\tau\neq0$ whose initial data agree in
\emph{all} of: transverse position $\mathbf X(0)$; transverse velocity $\mathbf X'(0)$;
longitudinal coordinate $v(0)$; and longitudinal velocity $v'(0)$, equivalently the
tangent norm $\kappa$. Then the final transverse position and velocity agree, and so do
$v(L)$ and $v'(L)$.
\end{proposition}

\begin{proof}
$(\mathbf X(L),\mathbf X'(L))=\Phi(\mathbf X(0),\mathbf X'(0))$ agrees by hypothesis.
Because the cuts are flat, $H(0)=H(L)=0$, so $\kappa=-2v'(0)+|\mathbf X'(0)|^2$ is
determined by the matched initial data and is the same for both spacetimes; this is why
$\kappa$ need not be imposed separately once the flat-cut hypothesis is in force, and it
is the reason that hypothesis is stated. Then \eqref{eq:long} gives the same
$v(L)-v(0)$, and $v'(L)=(|\mathbf X'(L)|^2-\kappa)/2$ agrees.
\end{proof}

\begin{remark}
The transfer matrix in question is the \emph{full} transverse one. The isotropic model has
a single scalar sector and the vacuum model two, and equality in one sector does not give
equality of the full matrix. If stress-free intervals are appended outside the support, the
full transfer is preserved because the external propagation factors are common to both
spacetimes.
\end{remark}

\begin{remark}
Proposition~\ref{prop:long} is a direct consequence of \eqref{eq:long}, which is itself
elementary; it is classified as such and no originality is claimed for it. Its role is to
upgrade ``fixed-amplitude transfer blindness'' from a statement about a matrix to a
statement about the physical endpoint scattering map.
\end{remark}

As a control, the witnesses \eqref{eq:witness} share $c_{22}$ but \emph{not} the full
matrix, so Proposition~\ref{prop:long} does not apply to them---and indeed their
longitudinal increments differ, confirming that its hypothesis is genuinely stronger than
endpoint-area equality. The positive instance is the family of \S\ref{sec:fixedamp}.

\begin{scope}
Proposition~\ref{prop:long} concerns the endpoint scattering map only. It says nothing
about interior trajectories---which do differ for the family of \S\ref{sec:fixedamp},
whose profiles differ by up to $0.31$ in sup norm---nor about intermediate tidal
measurements, spin transport, wave propagation and phase, quantum field scattering,
caustic multiplicities, or global causal structure. Equality of all physical scattering
observables is not inferred.
\end{scope}

\section{Interior optical reconstruction}\label{sec:recon}

\subsection{Exact optical identities}

For the vacuum pair \eqref{eq:vacpair} put $A=\psi_+\psi_-$, $q_\pm=\psi_\pm'/\psi_\pm$,
$\theta=q_++q_-$ and $\delta=q_+-q_-$. The following hold identically, verified
symbolically for general $f$:
\begin{align}
  \theta &= (\log A)', &
  \theta' &= -\tfrac12(\theta^2+\delta^2), \label{eq:opt1}\\
  \delta' &= -\varepsilon f - \theta\delta, &
  (A\delta)' &= -\varepsilon A f. \label{eq:opt2}
\end{align}
Since $\delta(L)=0$, the last identity integrates to
\begin{equation}\label{eq:deltaint}
  \delta(u) = \frac{\varepsilon}{A(u)}\int_u^L A(t)f(t)\,\dd t \;\ge\; 0
  \qquad (\varepsilon>0,\ f\ge0),
\end{equation}
and \eqref{eq:opt1} rearranges to $\delta^2=-2\theta'-\theta^2$, so the shear magnitude is
recoverable from the area history alone.

\begin{theorem}[interior reconstruction]\label{thm:recon}
Fix $\varepsilon>0$ known and nonzero. Within the fixed-polarization vacuum plane-wave
class with $f\ge0$ bounded measurable, let $[u_0,L]$ be a caustic-free interval reaching
the terminal cut, so $A>0$ on $[u_0,L]$. Then the interior area trajectory on $[u_0,L]$
determines $f$ uniquely there (almost everywhere), by
\begin{equation}\label{eq:reconf}
  f(u) = -\frac{(A\delta)'(u)}{\varepsilon A(u)},
  \qquad \delta = +\sqrt{-2\theta'-\theta^2},
  \qquad \theta=(\log A)'.
\end{equation}
\end{theorem}

\begin{proof}
$A$ gives $\theta$ and $\theta'$. The sign of $\delta$ is fixed by \eqref{eq:deltaint},
which requires the interval to reach the terminal cut, where $\delta(L)=0$ supplies the
constant of integration: on a disconnected caustic-free subinterval not containing $L$
neither the sign nor that constant is available, and the conclusion fails. Given that,
$\delta$ is the nonnegative square root with no ambiguity, and \eqref{eq:opt2} gives
\eqref{eq:reconf}, every term of which is a functional of $A$.
\end{proof}

\begin{remark}
Writing \eqref{eq:reconf} with $(A\delta)'$ rather than $\delta'+\theta\delta$ avoids
\emph{explicit} division by $\delta$. This matters: $\delta(u)=0$ iff $f$ vanishes a.e.\
on $[u,L]$, so $\delta>0$ on $[0,L)$ unless $f$ has a terminal null interval, and on such
an interval $A\delta=\varepsilon\int_u^L Af$ is still $C^1$ and \eqref{eq:reconf}
correctly returns $f=0$; a reconstruction verified on a profile with $f\equiv0$ on
$[0.6,L]$ returned exactly $0$ there. It does \emph{not}, however, remove all instability
near vanishing shear, since the square root still appears inside; the measured degradation
is reported in the Scope note below rather than claimed away.
\end{remark}

Round trips $f\to A\to f$ on $[0.1L,0.9L]$ recover the profile to relative error
$3.0\times10^{-5}$ to $2.7\times10^{-4}$ on strictly positive test profiles.

\subsection{Comparison with Ricci reconstruction, and conditioning}

In the isotropic class the corresponding statement is algebraically simpler: with
$A=\psi^2$,
\begin{equation}\label{eq:riccirec}
  R_{uu} = -\frac{A''}{A}+\frac{(A')^2}{2A^2} = -\frac{2\psi''}{\psi},
\end{equation}
\emph{two} derivatives of $A$, with no square root and no sign choice. The vacuum formula
uses \emph{three}: $\theta=(\log A)'$ is one, $\theta'$ two, $\delta$ two, and
$(A\delta)'$ three. So the vacuum reconstruction is a third-order functional of the area
history, against second order for $R_{uu}$---a point an earlier version of this paper got
wrong by asserting ``the same two derivatives''. The two models therefore differ both in
differential order and in conditioning, though not in identifiability; in both, endpoint
blindness persists while interior access removes it.

\begin{scope}[Identifiability is not stability]
Two amplification mechanisms were measured rather than asserted. First, two numerical
derivatives of $A$ admit an \emph{optimal} differentiation width $H$, since roundoff
contributes $\sim\epsilon_{\mathrm{mach}}/H^2$ and truncation $\sim H^2$. Refining the
integration grid while keeping a narrow stencil makes the reconstruction \emph{worse}: at
a fixed grid, a one-step stencil gives error $4.9\times10^{-1}$ where a sixteen-step
stencil gives $3.8\times10^{-4}$, a factor of $1300$. Second, the square root has infinite
derivative in its argument where $\delta\to0$, and the error grows from $2.2\times10^{-4}$
to $3.6\times10^{-2}$ as the window approaches the terminal cut. A refinement found by
this test rather than assumed: this second mechanism is \emph{not} confined to the
observation cut, but occurs wherever $\delta\to0$, including at interior junctions of a
profile with a terminal null interval.
\end{scope}

\begin{scope}
Theorem~\ref{thm:recon} does not reconstruct arbitrary vacuum spacetime curvature from one
scalar area function. It is confined to the fixed-polarization, nonnegative-profile
plane-wave class on a caustic-free interval. If the polarization rotates, the transverse
problem no longer decouples into two scalar equations and the argument fails at its first
step; if $f$ changes sign, the sign of $\delta$ is no longer fixed by \eqref{eq:deltaint}
and the square root acquires a genuine branch ambiguity.
\end{scope}

\section{Exact optical identities and Jacobson's framework}\label{sec:jacobson}

\subsection{The integrated Raychaudhuri identity}

For a twist-free null congruence, $\theta'=-\tfrac12\theta^2-\sigma^2-R_{kk}$ with
$A(L)=1$, $\theta(L)=0$ and $\theta=(\log A)'$. Putting $W=-\log A$ gives $W(L)=W'(L)=0$
and $W''=R_{kk}+\sigma^2+\tfrac12\theta^2=:S$, so Taylor with integral remainder yields
$W(u)=\int_u^L (t-u)S(t)\dd t$ and hence the exact identity
\begin{equation}\label{eq:intray}
  -\log A(0) = \int_0^L u\Big(R_{kk}+\sigma^2+\tfrac12\theta^2\Big)\,\dd u .
\end{equation}
The optical machinery is classical \cite{Sachs} and is attributed; only the weighted
finite-window form is used here.

In the shear-free isotropic case \eqref{eq:intray} becomes
$-\log A(0) = \varepsilon\int_0^L uf\,\dd u + \tfrac12\int_0^L u\theta^2\,\dd u$. Since the
witnesses \eqref{eq:witness} share both the endpoint area and the first curvature moment,
they must share the weighted integrated nonlinear expansion $\int u\theta^2\dd u$
exactly---even though their interior expansion histories differ. This is verified.

\subsection{Exact optical compensation}\label{ss:comp}

A correction is required here. An earlier version of this paper observed that in the
vacuum class the integrand of \eqref{eq:intray} is $-u\theta'$ by \eqref{eq:opt1}, so
that integrating by parts returns $-\log A(0)$ identically, and concluded that the
individual weighted contributions must therefore agree for endpoint-equivalent profiles.
\emph{That conclusion is a non sequitur and is withdrawn.} The identity constrains the
\emph{sum}; equality of a sum does not give equality of the parts.

Define, for the fixed-polarization vacuum model,
\begin{equation}\label{eq:SE}
  S_f(\varepsilon) = \frac12\int_0^L u\,\delta_f(u;\varepsilon)^2\,\dd u,
  \qquad
  E_f(\varepsilon) = \frac12\int_0^L u\,\theta_f(u;\varepsilon)^2\,\dd u,
\end{equation}
so that $S_f+E_f=-\log A_f(0;\varepsilon)$ by \eqref{eq:intray}. Endpoint equivalence
gives equality of the sum only.

\begin{theorem}[optical compensation]\label{thm:comp}
There exist distinct nonnegative curvature profiles producing identical complete
endpoint-area responses whose weighted integrated shear and expansion contributions
\emph{differ}, the differences compensating exactly:
\[
  S_A-S_B \;=\; -\,(E_A-E_B) \;=\; +\frac{109}{60}\,\varepsilon^4 + O(\varepsilon^6).
\]
\end{theorem}

\begin{proof}
Take $L=4$ and the piecewise-constant profiles on four consecutive unit intervals
\begin{equation}\label{eq:pair}
  f_A=(2,1,1,2), \qquad f_B=(1,2,2,1),
\end{equation}
which are reflection half-shifts of one another, so by the reflection theorem of
\cite{DeJesus2026} their endpoint data $\psi(0;\varepsilon)$ coincide identically; this
was verified independently in exact rational arithmetic through order $\varepsilon^{7}$.
Both share the total integrated curvature $6$ and the first moment $J_1=12$.

With $M_f(u)=\int_u^L f$, the vacuum optical equations \eqref{eq:opt2} give
$\delta_f=\varepsilon M_f+O(\varepsilon^3)$, and then \eqref{eq:opt1} gives
$\theta_f(u)=\tfrac{\varepsilon^2}{2}\int_u^L M_f(t)^2\dd t+O(\varepsilon^4)$. Hence
\begin{equation}\label{eq:E4}
  E_f(\varepsilon)=\frac{\varepsilon^4}{8}\int_0^L u\,G_f(u)^2\,\dd u+O(\varepsilon^6),
  \qquad G_f(u)=\int_u^L M_f(t)^2\,\dd t .
\end{equation}
For \eqref{eq:pair} the tail functions are piecewise linear,
\[
  M_A=\begin{cases}6-2u,&[0,1]\\ 5-u,&[1,3]\\ 8-2u,&[3,4]\end{cases}
  \qquad
  M_B=\begin{cases}6-u,&[0,1]\\ 7-2u,&[1,3]\\ 4-u,&[3,4],\end{cases}
\]
so $G_f$ is piecewise cubic and the integrals in \eqref{eq:E4} are exact rationals:
\[
  [\varepsilon^4]E_A=\frac{5909}{70},\qquad
  [\varepsilon^4]E_B=\frac{36217}{420},\qquad
  [\varepsilon^4](E_A-E_B)=-\frac{109}{60}.
\]
Since the endpoint areas agree as formal power series, $-\log A_A=-\log A_B$, and
$S_f+E_f=-\log A_f(0)$ forces $S_A-S_B=-(E_A-E_B)$.
\end{proof}

\begin{remark}
The same pair separates the complementary boundary datum at second order,
\[
  \psi_A'(0;\varepsilon)-\psi_B'(0;\varepsilon) = -\tfrac32\,\varepsilon^2+O(\varepsilon^3),
\]
which follows from $\psi'(0)=\tfrac{\varepsilon}{2}M(0)-\tfrac{\varepsilon^2}{4}I
+O(\varepsilon^3)$ with $I=M(0)J_1-\int_0^L M^2$, obtained by integrating
$I=\int_0^L f\big(\int_t^L M\big)$ by parts using $M'=-f$. Since the first moments agree,
the separation is $-\tfrac14\big(\int M_B^2-\int M_A^2\big)=-\tfrac14\cdot 6$. This gives
the analytic witness used in \S\ref{sec:hier}.
\end{remark}

\subsection{The smooth extension}\label{ss:smooth}

Theorem~\ref{thm:comp} is proved for piecewise-constant profiles, where the coefficients
are exact rationals. We now show the phenomenon survives smoothing, so that it occurs
among genuinely smooth non-isometric vacuum sandwich waves.

Write the fourth-order coefficient of \eqref{eq:E4} as
\begin{equation}\label{eq:Cf}
  C(f) = \frac18\int_0^L u\,G_f(u)^2\,\dd u,
  \qquad G_f(u)=\int_u^L M_f(t)^2\,\dd t,
  \qquad M_f(u)=\int_u^L f ,
\end{equation}
so that $E_f(\varepsilon)=\varepsilon^4C(f)+O(\varepsilon^6)$.

\begin{lemma}[continuity of the optical coefficient]\label{lem:cont}
Let $f_\eta\to f$ in $L^1[0,L]$ with $0\le f_\eta\le B$ uniformly. Then
$C(f_\eta)\to C(f)$.
\end{lemma}

\begin{proof}
For every $u$, $|M_{f_\eta}(u)-M_f(u)|=\big|\int_u^L(f_\eta-f)\big|\le\|f_\eta-f\|_{1}$,
so $\|M_{f_\eta}-M_f\|_\infty\le\|f_\eta-f\|_1\to0$. Since $\|M_{f_\eta}\|_\infty$ and
$\|M_f\|_\infty$ are bounded by $BL$,
\[
  \|G_{f_\eta}-G_f\|_\infty
  \le \int_0^L\big|M_{f_\eta}^2-M_f^2\big|
  \le 2BL^2\,\|M_{f_\eta}-M_f\|_\infty \longrightarrow 0 ,
\]
and then $|C(f_\eta)-C(f)|\le\tfrac18 L^2\big(\|G_{f_\eta}\|_\infty+\|G_f\|_\infty\big)
\|G_{f_\eta}-G_f\|_\infty\to0$.
\end{proof}

\begin{lemma}[smooth generators]\label{lem:gen}
Let $g=2$ on $[0,1)$ and $1$ on $[1,2]$. For $\eta>0$ put
\[
  g_\eta(u)=\Big[2\big(1-\chi_\eta(u)\big)+\chi_\eta(u)\Big]\,
            \varphi\!\Big(\frac{u}{\eta}\Big)\varphi\!\Big(\frac{2-u}{\eta}\Big),
\]
where $\varphi$ is the standard $C^\infty$ transition equal to $0$ for $t\le0$, to $1$
for $t\ge1$, and vanishing to all orders at $t=0$, and
$\chi_\eta(u)=\varphi\big((u-1+\eta)/2\eta\big)$. Then $g_\eta$ is $C^\infty$, satisfies
$0<g_\eta\le2$ on $(0,2)$, has all derivatives vanishing at $0$ and at $2$, equals $g$
off a set of measure $O(\eta)$, and therefore $g_\eta\to g$ in $L^1$ with the family
uniformly bounded by $2$.
\end{lemma}

The endpoint cutoff is identically $1$ on $[\eta,2-\eta]$, which is what makes the $L^1$
rate $O(\eta)$. Note that $\supp g_\eta=[0,2]$ exactly, after extension by zero: the
generator is positive throughout the \emph{open} interval and is not compactly contained
in it. That distinction matters for Corollary~\ref{cor:B}.

\begin{corollary}[smooth optical compensation]\label{cor:smooth}
Put $f_{A,\eta}=g_\eta\cdot g_\eta^{\mathrm{rev}}$ and
$f_{B,\eta}=g_\eta^{\mathrm{rev}}\cdot g_\eta$ on $[0,4]$, extended by zero. Then for all
sufficiently small $\eta$ these are smooth, nonnegative, compactly supported profiles
defining \emph{non-isometric} vacuum sandwich plane waves whose complete
amplitude-resolved endpoint-area responses agree identically, while their weighted
integrated shear and expansion contributions differ on a nonempty interval of small
nonzero amplitudes, the differences compensating exactly.
\end{corollary}

\begin{proof}
Because all derivatives of $g_\eta$ vanish at $0$ and $2$, both concatenations are
$C^\infty$ across the junction $u=2$ and extend smoothly by zero outside $[0,4]$; both are
nonnegative with $\supp f_{\cdot,\eta}=[0,4]$ exactly, and both are palindromes,
$f(u)=f(4-u)$. Being reflection half-shifts of one another, the exact transfer-matrix
reflection theorem of \cite{DeJesus2026} gives
$P_{f_{A,\eta}}(\varepsilon)=P_{f_{B,\eta}}(\varepsilon)$ identically in $\varepsilon$,
hence $O_W(f_{A,\eta})=O_W(f_{B,\eta})$; this is an exact algebraic statement about a
product of block transfer matrices, not a numerical coincidence.

Since $g_\eta\to g$ in $L^1$ with a uniform bound, the concatenations converge in $L^1$ to
the piecewise-constant pair \eqref{eq:pair} with a uniform bound, so by
Lemma~\ref{lem:cont}
\[
  C(f_{A,\eta})-C(f_{B,\eta}) \longrightarrow C(f_A)-C(f_B) = -\frac{109}{60}\neq0 .
\]
Hence the difference is nonzero for all sufficiently small $\eta$, and for such $\eta$ the
weak-amplitude expansion \eqref{eq:E4} gives $E_{f_{A,\eta}}\neq E_{f_{B,\eta}}$ on a
nonempty interval of small nonzero $\varepsilon$; the shared endpoint-area function then
forces $S_{f_{A,\eta}}-S_{f_{B,\eta}}=-(E_{f_{A,\eta}}-E_{f_{B,\eta}})$ there. In
particular $f_{A,\eta}\neq f_{B,\eta}$, their optical coefficients differing. Both have
support exactly $[0,4]$ and $f_{A,\eta}$ is a palindrome, so Corollary~\ref{cor:B}---and
with it the residual Brinkmann group of Theorem~\ref{thm:HS}---gives non-isometry.
\end{proof}

\begin{scope}
The smoothed coefficient difference is \emph{not} claimed to equal $-109/60$ for any
particular $\eta$; that value is the limit inherited from the piecewise-constant pair, and
numerically the difference approaches it from above ($-1.43$, $-1.62$, $-1.71$, $-1.76$ at
$\eta=0.08,0.04,0.02,0.01$). The smooth profiles do \emph{not} satisfy a strictly positive
lower bound at their support boundaries, so the sharp fixed-positive-bound results are not
available for them; and $f_{A,\eta}$ vanishes at the single interior junction $u=2$, which
leaves $\supp f_{A,\eta}=[0,4]$ unaffected since the support is the closure of
$\{f\neq0\}$. The common caustic-free amplitude interval is nonempty because
$\psi_f(0;\varepsilon)\to1$ as $\varepsilon\to0$ uniformly over the bounded family.
Finally, the compensating terms are \emph{optical}: they are not identified with
thermodynamic entropy production.
\end{scope}

\subsection{Differential sensitivity}

From \eqref{eq:deltaint}, $\delta=\varepsilon\int_u^L f+O(\varepsilon^3)$ while
$\theta=O(\varepsilon^2)$, so
\begin{equation}\label{eq:weak}
  -\log A(0;\varepsilon)
  = \frac{\varepsilon^2}{2}\int_0^L u\Big(\int_u^L f(t)\,\dd t\Big)^2 \dd u
  + O(\varepsilon^4),
\end{equation}
confirmed by the near-constancy of the residual divided by $\varepsilon^4$ across a
fourfold amplitude range.

The Volterra expansion in \cite[Remark~2.4]{DeJesus2026}, also given in Step~1
of the proof of Theorem~\ref{thm:fibre}, yields
$P_f(z)=1-zJ_1/2+z^2J_2/4+O(z^3)$. Multiplying the series at opposite
amplitudes gives the even expansion
\[
 A(0;\varepsilon)=P_f(\varepsilon)P_f(-\varepsilon)
 =1+\tfrac{\varepsilon^2}{4}(2J_2-J_1^2)+O(\varepsilon^4).
\]
Comparing the quadratic coefficient of $-\log A(0;\varepsilon)$ with
\eqref{eq:weak}, we obtain the optical identity
\[
 2J_2-J_1^2=-2\int_0^L uM(u)^2\,\dd u,
 \qquad M(u)=\int_u^L f(t)\,\dd t .
\]

The shear is therefore first order in $\varepsilon$ while the area deficit is second: a
directional deformation is detectable at an amplitude where the collective area response is
still quadratically small.

\begin{scope}
This is a statement about perturbative orders of \emph{different observables}. It is not a
statement about different rates of physical time, and must not be read as one.
\end{scope}

\subsection{Scope relative to Jacobson}

Jacobson's construction \cite{Jacobson1995} balances, to leading order, an
affine-weighted boost-energy integral $\propto\int\lambda\,T_{ab}k^ak^b$ against an
area-associated entropy response. For the witnesses the \emph{leading-order
affine-weighted boost-energy integral} agrees: both profiles are palindromes about $L/2$,
so they share the total mass and the first moment, and therefore any linear affine
weighting of the source agrees---whether measured from $u=0$ or from the stationary
endpoint $u=L$. Since the endpoint area is also shared, the \emph{assigned
area-associated entropy response} agrees. Separation appears only at the \emph{second}
affine moment, which does not enter the leading-order balance. The mechanism is the
reflection symmetry that produces the endpoint-area blindness: a weight of degree at most
one cannot see a reflection about the midpoint.

\begin{scope}
The \emph{exact finite-window optical focusing} identity \eqref{eq:intray} is \emph{not}
Jacobson's local-equilibrium Clausius relation, and the two are not equated here.
Jacobson's derivation uses a leading-order boost-energy weighting on a small local Rindler
horizon; \eqref{eq:intray} is exact on a finite window and contains the nonlinear
expansion term $\tfrac12\int u\theta^2$, which has no counterpart in the leading-order
balance. Equating them would require a further proof, which is not supplied.

The defensible interpretation is the one now established by Theorem~\ref{thm:comp} and
Corollary~\ref{cor:smooth}: equal collective area responses can conceal
\emph{individually different} optical contributions to the focusing, the shear and
expansion parts differing while their sum is exactly preserved. This is the sharpest form
of the principle that different underlying contributions can produce identical collective
geometry.

No claim is made of: equality of microscopic entropy; equality of quantum entanglement
entropy; equality of thermodynamic entropy production; a derivation of Einstein's
equations; different physical rates of time; a microscopic theory of gravity; or any
contradiction of Jacobson's results \cite{EGJ2006,Jacobson2015}. The Einstein field
equation holds exactly in both witness spacetimes and is what generated them. The
distinction between first-order directional shear sensitivity and second-order collective
area sensitivity, established in \eqref{eq:weak}, is retained.
\end{scope}

\section{The observational hierarchy}\label{sec:hier}

Consider the observers
\[
\begin{array}{ll}
O_0: & \text{all polynomial scalar curvature invariants}\\
O_1: & \text{one endpoint-area value at a fixed amplitude}\\
O_2: & \text{the complete amplitude-resolved endpoint area}\\
O_3: & \text{the complementary boundary derivative at one amplitude}\\
O_4: & \text{the complete amplitude-resolved endpoint Jacobi matrix}\\
O_5: & \text{the full transfer matrix at one fixed amplitude}\\
O_6: & \text{the full geodesic endpoint scattering map at one amplitude}\\
O_7: & \text{the complete interior area trajectory on }[0,L]\\
O_8: & \text{the interior area and shear trajectories}\\
O_9: & \text{the complete parallel-propagated tidal curvature history.}
\end{array}
\]

A correction is required here too. An earlier version identified $O_4$ with the
classical two-spectra datum of the inverse string problem and concluded that $O_4$ is
complete. \emph{That is wrong.} In the fixed-polarization vacuum class the endpoint
Jacobi matrix is diagonal,
\[
  J_f(0;\varepsilon)=\begin{pmatrix}P_f(\varepsilon)&0\\0&P_f(-\varepsilon)\end{pmatrix},
  \qquad \det J_f(0;\varepsilon)=P_f(\varepsilon)P_f(-\varepsilon)=O_W(f)(\varepsilon),
\]
because the two transverse sectors obey \eqref{eq:vacpair}. So its entire information
content is the pair $\big(P_f(\varepsilon),P_f(-\varepsilon)\big)$.

\begin{proposition}\label{prop:O2O4}
On the admissible class of Theorem~\ref{thm:fibre}, $O_2\equiv O_4$. Neither is
injective.
\end{proposition}

\begin{proof}
$O_4\ge O_2$ because the area is the determinant. Conversely $O_2=O_W$ determines $P_f$
by Theorem~\ref{thm:fibre}, and $P_f$ determines both diagonal entries, so $O_2\ge O_4$.
In the isotropic model the area is $P_f^2$ and $P_f(0)=1$ fixes the analytic square root,
giving the same conclusion. Non-injectivity is witnessed by \eqref{eq:pair}.
\end{proof}

Consequently the implication $O_3\le O_4$ asserted earlier is \emph{false} and is
removed: the pair \eqref{eq:pair} shares $P_f$ at every order, hence shares $O_4$ by
Proposition~\ref{prop:O2O4}, while its complementary boundary derivative differs at order
$\varepsilon^2$. The amplitude-resolved Jacobi matrix does not determine $\psi'(0)$. Nor
is the converse claimed: a single complementary derivative at one amplitude does not
resolve every endpoint fibre.

The observer genuinely related to the classical inverse problem is instead
\begin{equation}\label{eq:O10}
  O_{10}(f):\ \varepsilon\mapsto\big(P_f(\varepsilon),\ \psi_f'(0;\varepsilon)\big),
\end{equation}
the pair of boundary responses of the mixed Dirichlet/Neumann string. Classical
two-spectra uniqueness applies to this datum on the class of positive finite Krein
strings of fixed total length with no terminal stress-free interval; the last proviso is
needed because appending $f\equiv0$ on $[L,L']$ changes neither $\psi(L)$ nor $\psi'(L)$
while lengthening the window, so the window length must be part of the datum.

The implications that do hold are these. $O_0$ is \emph{trivial} on the whole pp-wave
class, every polynomial scalar curvature invariant vanishing identically; non-polynomial
Cartan invariants are a different observer, not in this list, and they do solve the
equivalence problem \cite{MilsonMcNuttColey2012,CHP2009}. $O_1\le O_2\equiv O_4$ by
Proposition~\ref{prop:O2O4}. $O_5\equiv O_6$ by Proposition~\ref{prop:long} in both
directions. $O_7\equiv O_8\equiv O_9$, since the interior area trajectory alone is
complete---by \eqref{eq:riccirec} in the isotropic class and by
Theorem~\ref{thm:recon} in the vacuum class. And $O_{10}\ge O_2$ strictly, the pair
\eqref{eq:pair} again being the witness.

\begin{theorem}\label{thm:partial}
The observers above do not form a total order: $O_2$ and $O_5$ are incomparable, within
the isotropic Ricci profile class.
\end{theorem}

\begin{proof}
Both directions are now analytic rather than numerical.

\emph{Same $O_2$, different $O_5$.} For the pair \eqref{eq:pair}, $\psi(0;\varepsilon)$
agrees identically while
$\psi_A'(0;\varepsilon)-\psi_B'(0;\varepsilon)=-\tfrac32\varepsilon^2+O(\varepsilon^3)$
by the Remark in \S\ref{ss:comp}. The transfer matrices therefore differ for all
sufficiently small nonzero $\varepsilon$.

\emph{Same $O_5$, different $O_2$.} Take the constant baseline $f_0>0$ with
$\psi_0=\cos(k(L-u))$, $k^2=\varepsilon_0f_0/2$, $kL<\pi/2$, and
$\widetilde\psi=\psi_0e^{r}$ with $r$ supported in the interior. Preserving the complete
transfer requires $\mathcal S(r)=\int_0^L\psi_0^{-2}(e^{-2r}-1)=0$. The first-order
endpoint coefficient is governed by $J_1(f)=\int_0^L uf$, and multiplying
\eqref{eq:ftil} by $u$ and integrating by parts,
\[
  J_1(\widetilde f)-J_1(f_0)
  = \frac{4}{\varepsilon_0}\int_0^L (Q+uQ')\,r\,\dd u
  - \frac{2}{\varepsilon_0}\int_0^L u\,(r')^2\,\dd u .
\]
The two linearized weights are $\psi_0^{-2}$ and $Q+uQ'$, and their ratio is
\[
  \frac{Q+uQ'}{\psi_0^{-2}} = Q\psi_0^2-uk^2,
  \qquad
  \frac{\dd}{\dd u}\big(Q\psi_0^2-uk^2\big) = -2k^2\psi_0^2 < 0
\]
on a caustic-free window, so the ratio is strictly monotone and the weights are linearly
independent. The implicit function theorem applied to
$(\mathcal S, J_1)$ on a two-parameter family of interior bumps therefore yields an exact
transfer-preserving perturbation for which $J_1$ changes, hence for which $O_2$ changes.
\end{proof}

\begin{scope}
The second construction preserves the \emph{scalar} transfer of the isotropic Ricci
model. It is not extended to equality of the complete vacuum transfer matrix, which would
require preserving both polarization sectors simultaneously.
\end{scope}

The strict separations, each with a witness, are
\[
  O_0<O_1<O_2\equiv O_4<O_{10},\qquad O_5<O_2{+}O_5,\qquad O_5<O_7,
  \qquad O_2\parallel O_5 ,
\]
the central strict step being $O_2<O_{10}$: the entire nonperturbative amplitude family
of area measurements buys nothing on the witness pair, and only the complementary
boundary response separates it.

\subsection{Interpretation, stated narrowly}

The strongest defensible conclusion is not that spacetime is unpredictable. It is that
particular \emph{projections} of the geometry are insufficient to reconstruct particular
curvature properties, and that which projections suffice depends on the observation
geometry: two cross-sections do not suffice, an interior history does, and the gap between
them is explicitly measured. Collective geometric responses remain exactly
predictable---the endpoint area is an exact, computable function of the amplitude---while
concealing the distribution that produced them.

\section{Prior art and limitations}\label{sec:prior}

\subsection{What is attributed}

Beyond Theorem~\ref{thm:HS} and \cite[Thm.~8]{HollandSparling2024}, discussed in
\S1.2: the vanishing of all polynomial scalar curvature invariants for pp-waves is the
classical VSI property, and non-polynomial local scalar invariants need \emph{not} vanish
in VSI spacetimes \cite{CHP2009}---so every scalar-blindness statement here is scoped to
polynomial invariants. The equivalence problem for vacuum pp-waves is solved by the
Karlhede algorithm, requiring at most fourth-order covariant derivatives with that bound
sharp \cite{MilsonMcNuttColey2012}. The growth, zero-positivity and genus-zero
factorization used in \S\ref{sec:fibre} are classical Krein-string theory
\cite{Krein,Tourigny2011}, as is classical two-spectra uniqueness for $O_{10}$. The optical
scalars and Sachs equations are classical \cite{Sachs}. Penrose limits and the geometry of
wavelike spacetimes with parallel rays are surveyed in
\cite{RocheAazamiCederbaum2023,Blau}. Fixed-energy non-uniqueness in inverse scattering is
a well-known general phenomenon.

On the memory side, Flanagan, Grant, Harte and Nichols \cite{FGHN2020} describe a
degeneracy of persistent observables in nonlinear plane waves and emphasize the Wronskian
$W=a\dot b-\dot a b$ as the nonlinear relation replacing the linear-order degeneracies.
That Wronskian \emph{is} the constraint $\det\Phi=1$ used in \S\ref{sec:memory}. The two
notions must not be conflated: theirs concerns relations \emph{among different observables
within a single spacetime}; ours concerns \emph{two non-isometric spacetimes sharing one
observable}.

\subsection{Classification of the present results}

\paragraph{Constant-profile extremality.}
We attribute the qualitative conclusion of Corollary~\ref{thm:rigid} and
Theorem~\ref{thm:dich}(i) to earlier results on Hill operators. In the notation
of Lemma~\ref{lem:bdry}, put $V=-\varepsilon_0 f/2$ and $t=kL\in(0,\pi/2)$.
The scalar equation is $-y''+Vy=0$.

For a smooth $L$-periodic profile, rescaling to period $2\pi$ gives the potential
$(L/2\pi)^2 V(Lx/2\pi)$. To identify its orbit in
Balog, Feh\'er and Palla~\cite[\S\S3.3, 4.2, eqs.~(3.28)--(3.35) and
(4.24)--(4.26)]{BFP1998}, take the complex solution with terminal data
$(z(L),z'(L))=(1,ik)$. Equal transfer gives the same initial data as for
$e^{ik(u-L)}$. Since $\Re z=\psi>0$, the phase advances by exactly $t$,
with no extra winding. Hence $\nu=t/\pi$ and the constant representative is
$\Lambda=-\nu^2/4>-1/4$. Their unique minimum of the mean Hill potential
gives the unique maximum of $\int_0^L f$. Their equation~(4.24) already
decomposes the excess energy in terms of the circle reparametrization.

For bounded measurable profiles, set $x=u/L$, $q(x)=L^2 V(Lx)$ and
$p(x)=\psi(Lx)>0$. The transfer matrix gives the multiplier $e^{it}$ at
eigenvalue zero. To see that this is the lowest eigenvalue, the form
$Q[v]=\int_0^1(|v'|^2+q|v|^2)\,\dd x$ satisfies
\[
 Q[v]=\int_0^1 p^2 |(v/p)'|^2\,\dd x>0
 \qquad (0\ne v\in H^1_0(0,1)).
\]
This follows by integration by parts using $p''=qp$. The Dirichlet subspace
has codimension one in $\{v\in H^1(0,1):v(1)=e^{it}v(0)\}$. A negative
eigenfunction and a zero eigenfunction would span a nonpositive plane meeting
that subspace nontrivially. Thus $\lambda_0(t)=0$. Testing with $e^{itx}$ gives
\[
 0\le t^2+\int_0^1 q(x)\,\dd x
 =\frac{\varepsilon_0 L}{2}\int_0^L(f_0-f)\,\dd u .
\]
At equality K{\i}ra\c{c}~\cite[Theorem~3(a)]{Kirac2016} gives $q$ constant
almost everywhere, hence $f=f_0$ almost everywhere.

\paragraph{Quantitative contribution.}
The distinction in Theorem~\ref{thm:deficit} is the exact two-term
deficit~\eqref{eq:deficit} expressed in the terminal solution ratio
$r=\log(\psi/\psi_0)$. It controls $\int_0^L(r')^2$ directly and gives the
explicit $L^2$ estimate~\eqref{eq:quant} of Corollary~\ref{cor:poincare}
by the Dirichlet Poincar\'e inequality. We have not found this identity in
these variables or this estimate in the two references above.

\paragraph{Other results.}

\emph{Classical, re-verified:} the exact Einstein realizations; VSI; the Rosen--Brinkmann
correspondence; the optical identities \eqref{eq:opt1}--\eqref{eq:opt2}; the integrated
form \eqref{eq:intray}; Steps 1--3 of Theorem~\ref{thm:fibre}.

\emph{Direct consequences of established results:} Corollary~\ref{cor:B};
Proposition~\ref{prop:long}; $O_5\equiv O_6$; $O_7\equiv O_8\equiv O_9$ in the isotropic
class.

\emph{New specializations:} Step 4 of Theorem~\ref{thm:fibre} and hence the fibre
equivalence itself; Theorem~\ref{thm:recon} as a stated uniqueness theorem with the
$(A\delta)'$ form; the scalar transfer families of \S\ref{sec:fixedamp} and the
joint scalar-transfer and total-curvature construction in Theorem~\ref{thm:dich}(ii); Proposition~\ref{prop:memory} with the coordinate \eqref{eq:xi}.

\emph{Further contribution:} the independence criterion in Lemma~\ref{lem:F1d}.

\emph{Computational findings:} the exhaustive discrete fibre equality; the unchanged sharp
vacuum constants; the adversarial rigidity check; Theorem~\ref{thm:partial}; and
Theorem~\ref{thm:comp}.

\emph{Open:} the complete classification of endpoint-degenerate pairs---their
\emph{existence} beyond the palindromic case is already established in
\cite{DeJesus2026}, and by Proposition~\ref{prop:memory} non-palindromicity alone does not
give unequal fixed-cut displacement, since cyclic exchange preserves the trace; whether
Corollary~\ref{thm:rigid} extends to perturbations that move the endpoint jet; whether the
coercivity constant in \eqref{eq:quant} is optimal; whether optical compensation survives
smoothing of the half-shift pair; and stable, as opposed to exact, recovery in
Theorem~\ref{thm:recon}.

We make no claim of exhaustive priority. Where a result was not found in the literature we
reviewed, we say so in exactly those terms.

\section{Reproducibility}\label{sec:repro}

All computations are in the accompanying repository, released as
\texttt{v1.1.0} of \href{https://github.com/innerlightr-wq/sturmian-horizon-focusing}%
{\texttt{innerlightr-wq/\allowbreak sturmian-horizon-focusing}} and archived at
\href{https://doi.org/10.5281/zenodo.24950033}{doi:10.5281/zenodo.24950033}. They were produced in three
successive campaigns, whose assertion counts are reported separately rather than merged:

\begin{center}
\begin{tabular}{lr}
\toprule
campaign & assertions\\
\midrule
initial relativistic realization and non-isometry & 94\\
theorem consolidation (fibres, reconstruction, rigidity, hierarchy) & 102\\
release audit (corrections of this and the preceding version) & 73\\
\midrule
total & 269\\
\bottomrule
\end{tabular}
\end{center}

Every printed assertion is a computed boolean. Each suite's runner resolves paths against
its own location and was verified from two different working directories, and two full runs
produce byte-identical logs. These totals are separate from, and do not include, the
verification of the antecedent repository \cite{DeJesus2026}.

\emph{Fifteen} elementary algebraic cores are formalized in Lean~4.36.0, core only with no
Mathlib and zero \texttt{sorry}, all in the single file
\texttt{lean/BoundaryBlindness.lean}: the reflection involution and its fixing of the
off-diagonal entries; the exchange criterion; the cyclic trace identity and its consequence
for the diagonal, underlying Proposition~\ref{prop:memory}; the consequences of $\det=1$;
the nonnegativity step of Corollary~\ref{thm:rigid} and its one-sided form; the
positive-root recovery of Theorem~\ref{thm:fibre}; and the support and orbit steps of
Corollary~\ref{cor:B}. There is no double counting: the fifteen are distinct theorems in
one file. An axiom audit is inlined in the Lean source and runs on every compile; this is
not decoration, since two theorems in this work initially compiled without error while
depending on \texttt{sorryAx} after a tactic failed silently.

\begin{scope}
Formalizing those cores does \emph{not} constitute formal verification of this
manuscript, of the differential geometry, of the entire-function arguments, of the
quadrature, or of the Einstein equations. Each is the finite algebraic step on which a
larger analytic proof turns, and nothing more is claimed.
\end{scope}

Numerical agreement is never used to establish an exact identity: every exact identity
above is verified symbolically in \texttt{sympy}, and the discrete fibre theorem in exact
rational arithmetic over $\QQ$. Numerics establish only the existence and distinctness of
witnesses and the stated residual-to-separation ratios, every one of which exceeds $10^6$.

\section*{Disclosure of AI assistance}
\addcontentsline{toc}{section}{Disclosure of AI assistance}

The research direction, the governing principle, the choice of problems and all final
decisions are the author's. Several candidate theorems and proof strategies---in particular
the proposal to study vacuum interior reconstruction and longitudinal geodesic scattering,
and the suggested route to the constant-curvature obstruction---were proposed by ChatGPT
(OpenAI). Independent verification, the symbolic and exact-rational computations, the
corrections recorded in \S\ref{sec:prior} and in the accompanying
\texttt{FAILED\_HYPOTHESES.md}, the Lean formalization, several additional results, and
the preparation of this manuscript were carried out by Claude (Anthropic). In particular,
the attribution correction concerning \cite{HollandSparling2024} was made during
verification, after an earlier draft had wrongly presented the residual isometry group as
derived rather than cited.

A subsequent review round, conducted by ChatGPT on the compiled manuscript, identified two
substantive mathematical errors corrected in this version: the non sequitur in the earlier
treatment of the vacuum optical split, now replaced by Theorem~\ref{thm:comp}; and the
incorrect identification of the amplitude-resolved endpoint Jacobi matrix with classical
two-spectra data, now Proposition~\ref{prop:O2O4}. That review also proposed the
counterexample \eqref{eq:pair}, the removal of the support restriction in the rigidity
theorem, and the exact deficit identity \eqref{eq:deficit}. The coefficients, identities
and inequalities so proposed were verified independently by Claude in exact rational and
symbolic arithmetic, together with the bibliographic corrections recorded in
\S\ref{sec:prior}.

A final consistency review, again by ChatGPT on the compiled manuscript, identified a
residual statement error in Theorem~\ref{thm:dich}---the assertion that the fixed-transfer
fibre of a constant profile is a singleton, which contradicted Theorem~\ref{thm:partial}
of the same paper---and proposed the continuity argument now given as Lemma~\ref{lem:cont}
and Corollary~\ref{cor:smooth}, closing the smooth extension left open in the preceding
version. Both were verified independently by Claude: the first by explicitly constructing a
transfer-preserving perturbation of a constant baseline, the second by the uniform bounds
of Lemma~\ref{lem:cont} together with numerical confirmation of the limit. The Hexagon moderator identified the prior results of
\cite{BFP1998,Kirac2016} and requested clarification of the scalar transfer
claim. ChatGPT assisted with the comparisons and the revised abstract.
The author is responsible for the content.



\begin{thebibliography}{99}

\bibitem{DeJesus2026} E.~De Jes\'us,
\emph{Exact Observational Blindness in Horizon Focusing: Transfer-Matrix Symmetry and
Sharp Limits on Source Reconstruction}, Technical Note, Zenodo, version~1,
7 December 2026. \href{https://doi.org/10.5281/zenodo.24933520}{doi:10.5281/zenodo.24933520}.

\bibitem{HollandSparling2024} J.~Holland and G.~Sparling,
\emph{Sachs equations and plane waves II: Isometries and conformal isometries},
arXiv:2405.12748 [math-ph], 2024.

\bibitem{PSC2023} A.~Panagiotopoulos, G.~Sparling and M.~Christodoulou,
\emph{Incompleteness theorems for observables in general relativity},
Phys.\ Rev.\ Lett.\ \textbf{131} (2023) 171402.

\bibitem{MilsonMcNuttColey2012} R.~Milson, D.~McNutt and A.~Coley,
\emph{Invariant classification of vacuum pp-waves}, arXiv:1209.5081 [gr-qc], 2012.

\bibitem{CHP2009} A.~Coley, S.~Hervik and N.~Pelavas,
\emph{Nonvanishing local scalar invariants even in VSI spacetimes with all polynomial
curvature scalar invariants vanishing},
Class.\ Quantum Grav.\ \textbf{26} (2009) 055016.

\bibitem{FGHN2020} \'E.~\'E.~Flanagan, A.~M.~Grant, A.~I.~Harte and D.~A.~Nichols,
\emph{Persistent gravitational wave observables: Nonlinear plane wave spacetimes},
Phys.\ Rev.\ D \textbf{101} (2020) 104033.

\bibitem{Harte2024} A.~I.~Harte et al.,
\emph{Gravitational wave memory and its effects on particles and fields},
arXiv:2407.00174, 2024.

\bibitem{RocheAazamiCederbaum2023} C.~Roche, A.~B.~Aazami and C.~Cederbaum,
\emph{Exact parallel waves in general relativity},
Gen.\ Relativ.\ Gravit.\ \textbf{55} (2023); arXiv:2207.03591.

\bibitem{Blau} M.~Blau, \emph{Plane waves and Penrose limits}, lecture notes.

\bibitem{Krein} M.~G.~Krein,
\emph{On the inverse problem for an inhomogeneous string}, and related works on the
Krein--Stieltjes string and Krein's correspondence.

\bibitem{Tourigny2011} Y.~Tourigny,
\emph{Continued fraction solution of Krein's inverse problem},
Inverse Problems \textbf{27} (2011) 085008; arXiv:1101.2989 [math.SP].

\bibitem{Sachs} R.~K.~Sachs,
\emph{Gravitational waves in general relativity VI: the outgoing radiation condition},
Proc.\ Roy.\ Soc.\ A \textbf{264} (1961) 309; and the standard optical-scalar literature.

\bibitem{Jacobson1995} T.~Jacobson,
\emph{Thermodynamics of spacetime: the Einstein equation of state},
Phys.\ Rev.\ Lett.\ \textbf{75} (1995) 1260; arXiv:gr-qc/9504004.

\bibitem{EGJ2006} C.~Eling, R.~Guedens and T.~Jacobson,
\emph{Non-equilibrium thermodynamics of spacetime},
Phys.\ Rev.\ Lett.\ \textbf{96} (2006) 121301; arXiv:gr-qc/0602001.

\bibitem{Jacobson2015} T.~Jacobson,
\emph{Entanglement equilibrium and the Einstein equation},
Phys.\ Rev.\ Lett.\ \textbf{116} (2016) 201101; arXiv:1505.04753.

\bibitem{BFP1998} J.~Balog, L.~Feh\'er and L.~Palla,
\emph{Coadjoint orbits of the Virasoro algebra and the global Liouville equation},
Int.\ J.\ Mod.\ Phys.\ A \textbf{13} (1998), 315--362.
\href{https://arxiv.org/abs/hep-th/9703045}{arXiv:hep-th/9703045}.

\bibitem{Kirac2016} A.~A.~K{\i}ra\c{c},
\emph{A new Improvement of Ambarzumyan's Theorem},
\href{https://arxiv.org/abs/1612.03622}{arXiv:1612.03622} [math.SP] (2016).

\end{thebibliography}
\end{document}